\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\br}[1]{\left\langle #1\right\rangle}
\newcommand{\e}{\operatorname{e}}
\newcommand{\Syr}{\operatorname{Syr}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cost}{\mathcal J}
\newcommand{\wh}{\mathcal W}
\newcommand{\suc}{\mathcal S}
\allowdisplaybreaks
\hypersetup{pdftitle={Joint Residue Laws for Collatz Words and Two Conjectures of Rees},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, Syracuse map, geometric distributions, uniform compositions, parity words, joint equidistribution, Fourier estimates}}
\title{\Large\bfseries\MakeUppercase{Joint Residue Laws for Collatz Words}\\
  \MakeUppercase{and Two Conjectures of Rees}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 24 December 2026}
\begin{document}
\maketitle\vspace*{-2.25\baselineskip}
\begin{abstract}
Prescribe $s$ successive division exponents of the Syracuse map and take
the least positive odd integer realizing them. How much of the next
parity word looks random once part of this integer is known?
For independent geometric exponents of mean $\mu\ge1+\epsilon$, we
obtain a joint relative asymptotic for a ternary residue of the start,
a dyadic residue of the odd endpoint and a short interval in one of
two normalized coordinates. For every fixed $A>0$ the available precision grows linearly with $s$.
Each subsequent parity pattern within the remaining precision has
its fair-coin probability with relative error $O_{\epsilon,A}(s^{-A})$.
The same estimates hold for uniform positive compositions of every
$S\ge(1+\epsilon)s$, with no upper bound on $S/s$.
For integers in translated intervals we also count prescribed
numbers of odd steps jointly with residues at both ends.
For geometric exponents the odd endpoint law proves Conjecture~1 of
Mary Rees (\href{https://arxiv.org/abs/2404.12279v2}{arXiv:2404.12279v2}).
A separate Fourier estimate for the unreduced digit sum proves
her Conjecture~4.1.
We sum positive bounds for adjacent exchanges by separating integer
carry records on disjoint segments of a single word.
The Lean~4 formalization covers all numbered results and takes two
external Diophantine theorems as explicit inputs where needed.%
\footnote{See \texttt{fourier-rees} in \url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{How many further bits can be predicted?}\label{sec:results}

Write $T(x)=x/2$ for even $x$ and $T(x)=(3x+1)/2$ for odd $x$.
On positive odd integers put
\[
 \Syr(x)=(3x+1)/2^{v_2(3x+1)}.
\]
Specify the first $s$ successive values of the exponent in this
formula, say $e_1,\ldots,e_s\ge1$. Put $E_i=e_1+\cdots+e_i$,
$E_0=0$, $S=E_s$ and $L_i=S-E_{i-1}$. Let $N_*$ be the least
positive odd integer realizing the specification. At any other
starting point in the same class the future can change. What can we
say about the future at this particular representative?

The list $(2,2,1)$ illustrates a difficulty. The first five shortcut
parities $10101$ give the class $1\bmod 32$. Starting at $1$ indeed
gives those five parities, but $T^5(1)=2$ is even. The specified last
exponent forces the \emph{next} parity to be odd. The least start
is $33$ and its successive odd values are $33,25,19,29$.
A digit question of Rees uses the unreduced sum $56$ associated
with this word. Modulo eight the shortcut endpoint, the odd
endpoint and the unreduced sum are $2,5,0$, respectively.

We use either of two laws, with $\epsilon>0$ fixed.
\begin{enumerate}
\item Choose the $e_i$ independently with
$\Prob(e_i=t)=\mu^{-1}(1-\mu^{-1})^{t-1}$, $t\ge1$,
where $\mu\ge1+\epsilon$.
\item Prescribe $S\ge(1+\epsilon)s$ and choose a uniform composition
of $S$ into $s$ positive parts.
\end{enumerate}
The estimates below are uniform, including when $\mu$ or $S/s$
depends on $s$ and tends to infinity. All asymptotic statements
are for $s\to\infty$. A constant $v>0$ called a
width can always be decreased. Its value can depend on $\epsilon$
and the requested error exponent $A$.

Three different ways of recording a word will be useful. Write
$[x]_m$ for the least nonnegative residue. In a phase such as
$[2^{-L}]_m/m$ we first invert $2^L$ modulo $m$, then divide the
representative by $m$ in $\R$. Put
\[
 N=2^S,\qquad M=3^s,\qquad B=\sum_{i=1}^s 3^{s-i}2^{E_{i-1}} .
\]
The \emph{raw} source and end coordinates and their \emph{canonical}
representatives are
\begin{align}
 Z&=\sum_{i=1}^s2^{E_{i-1}}[-3^{-i}]_{2^{L_i}},
 &W&=\sum_{i=1}^s3^{s-i}[2^{-L_i}]_{3^i},\label{eq:raw}\\
 n&=[Z]_N=[-M^{-1}B]_N,
 &u&=[W]_M=[N^{-1}B]_M.\label{eq:canon}
\end{align}
Write $y=\Syr^s(N_*)$ and $d=\ind_{\{u\ {\rm even}\}}$. We will prove
\begin{equation}\label{eq:actual}
 (Z,W)=(n,u)+c(N,M),\qquad
 (N_*,y)=(n,u)+d(N,M)
\end{equation}
with a common integer carry $c$ in the first pair. In the example,
$(Z,W)=(65,56)$ and $c=2$. The parity word uses dates $0$ through
$S-1$, with an additional one at date $S$ for the odd realization.

\subsection{The two push-forwards}
For integers $h,p\ge0$ put $H=3^h$, $P=2^p$, $K=HP$. Write
$\e(t)=\exp(2\pi\mathrm i t)$. Unsubscripted logarithms are natural.

\begin{theorem}[Iteration from the least representative]\label{thm:odd}
For every $A>0$ there is a width $v>0$ such that, under either law,
for all integers $1\le p\le vs$ and odd classes $b$ modulo $2^p$,
\begin{equation}\label{eq:odd}
 \Prob\big(\Syr^s(N_*)\equiv b\bmod 2^p\big)
       =2^{1-p}\big(1+O_{\epsilon,A}(s^{-A})\big).
\end{equation}
\end{theorem}

\begin{theorem}[Joint residues]\label{thm:joint}
Given $A>0$, there exists $v>0$ such that, under either law, whenever
$\log_2 K\le vs$,
\[
 \Prob(V\equiv a\bmod H,\ U\equiv b\bmod P)
      =K^{-1}\big(1+O_{\epsilon,A}(s^{-A})\big)
\]
uniformly in $a,b$ for $(V,U)=(n,u)$ and for $(V,U)=(Z,W)$.
For the raw coordinates we also have
\begin{equation}\label{eq:absraw}
 \sum_{\substack{0\le a<H,\ 0\le b<P\\(a,b)\ne(0,0)}}
 \big|\E\e(aZ/H+bW/P)\big|\ll_{\epsilon,A}s^{-A}.
\end{equation}
\end{theorem}

The specialization $h=0$ of Theorem~\ref{thm:joint} gives
$\Prob(W\equiv b\bmod P)=P^{-1}(1+O_{\epsilon,A}(s^{-A}))$
for \emph{every} class. By the digit identity in
Lemma~\ref{lem:coordinates} this is the test in Rees
\cite[Conjecture~4.1]{rees}. Indeed, at $h=0$ the sum in
\eqref{eq:absraw} is the sum of absolute values in
\cite[Lemma~4.4]{rees}, since changing the Fourier sign just
permutes the nonzero frequencies.

In \cite[Conjecture~1 and Section~2.7]{rees}, the integer
$N(e_1,\ldots,e_s,1)$ is our $N_*$. The last $1$ specifies odd
parity at time $S$ and imposes no condition on the next gap.
Conjecture~1 asks for $\Prob(y\bmod P\in D)\le 4s\,|D|/P$
for every set $D$ of classes.
Theorem~\ref{thm:odd} gives the factor $2+O_{\epsilon,A}(s^{-A})$
in place of $4s$ when $p\ge1$. Corollary~\ref{cor:rees} gives both
answers with a common width and no lower threshold on $s$.
We make no claim here about Conjectures~2 or~4.5 of \cite{rees}.

\subsection{Sharing precision between three tests}
Let $\rho=\log_2 3$, and allow either endpoint of a real interval to
be present or absent. We always fix just one of
\[
                            r=n/N,\qquad r=u/M.
\]
Indeed $0<u/M-n/N<2^{-s}$. Treating the two real coordinates as
independent would give false conclusions.

\begin{theorem}[Joint residues and a real window]\label{thm:window}
Fix $\epsilon,A>0$. There is a $v>0$ such that under either law the
following estimates hold uniformly for $h,p,q\ge0$ integral,
\[
 Q=3^h2^{p+q},\qquad \rho h+p+q\le vs,\qquad
 J\subset[0,1],\quad |J|=2^{-q}.
\]
For any classes $a\bmod H$ and $b\bmod P$,
\begin{equation}\label{eq:window}
 \Prob(n\equiv a\bmod H,\ u\equiv b\bmod P,\ r\in J)
             =Q^{-1}(1+O_{\epsilon,A}(s^{-A})).
\end{equation}
If $p\ge1$, $b$ is odd and $j\in\{0,1\}$, then
\begin{equation}\label{eq:actualwindow}
 \Prob(N_*\equiv a\bmod H,\ y\equiv b\bmod P,\ d=j,\ r\in J)
             =Q^{-1}(1+O_{\epsilon,A}(s^{-A})).
\end{equation}
\end{theorem}

Each parity branch has mass asymptotic to $1/Q$. Their sum has main
term $2/Q$. Given $d$, we have $N_* /(2N)=(d+n/N)/2$ and
$y/(2M)=(d+u/M)/2$. Thus a half-open dyadic interval in $n/N$
and a choice of $d$ specify the top $q+1$ bits of the start,
padded to length $S+1$. We can and do take $v<1$.

\begin{corollary}[A prescribed future word]\label{cor:word}
Keep the notation and laws of Theorem~\ref{thm:window} and set
\[
 E=\{N_*\equiv a\bmod H,\ d=j,\ r\in J\}.
\]
If $\rho h+q+1+m\le vs$, the event $E$ has positive probability
for all sufficiently large $s$. Uniformly in $\omega\in\{0,1\}^m$,
\begin{equation}\label{eq:predict}
 \Prob\big((T^i y\bmod2)_{1\le i\le m}=\omega\mid E\big)
       =2^{-m}(1+O_{\epsilon,A}(s^{-A})).
\end{equation}
One may instead condition only on $N_*\equiv a\bmod H$, with
$\rho h+1+m\le vs$.
\end{corollary}

The first bit in \eqref{eq:predict} is read at $T y$. At date zero
$y$ is always odd. The condition and the target may both have
exponentially small probability. In Section~\ref{sec:future} we use
the relative bound to control whole lists of waiting times and the
chance of failing a geometric decrease at any of a range of future
odd steps. In particular, Corollary~\ref{cor:reesdecrease}
gives the decrease in \cite[(4.2.2)]{rees} under either law.
The sampling law is essential. The results do not prove descent
for every start.

\begin{theorem}[Real projections]\label{thm:real}
For each $A>0$ there are $v,C>0$ such that the following bounds
hold under either law for $\log_2 K\le vs$. For $r=n/N$ or $u/M$
and any interval $I\subset[0,1]$ of length $1/P$ we have
\[
 \Prob(n\equiv a\bmod H,\ r\in I)=K^{-1}(1+O_{\epsilon,A}(s^{-A})).
\]
For $r=Z/N$ or $W/M$ and any interval $I$ of length $1/P$
anywhere on the real line, we have
\[
 \Prob(Z\equiv a\bmod H,\ r\in I)
      \le K^{-1}(1+Cs^{-A}).
\]
\end{theorem}

One can also count actual integers without choosing a least
representative. For example, prescribe the number $s$ of odd
inputs among the first $S$ steps from an integer $x\in[X,X+L)$.
With $S\ge (1+\epsilon)s$, the count in a joint class of
$x\bmod H$ and $T^S x\bmod P$ is
\[
           \binom{S}{s}\frac{L}{2^S K}
                     (1+O_{\epsilon,A}(s^{-A}))
 \qquad\text{if}\qquad K\max(1,2^S/L)\le2^{vs}.
\]
Here $X\ge0$ and $L>0$ are real. The endpoint may be even.
Requiring $x$ to be odd multiplies the main term by $s/S$.
Theorem~\ref{thm:translated} and Corollary~\ref{cor:flanks}
include a version with prescribed words on either side of the block.

\subsection{Relation to other work}

The coding of input parities by residues modulo a power of two
goes back to the work of Terras and Everett \cite{terras,everett}.
Rees \cite{rees} formulates the push-forward questions using
geometric division exponents and the binary digits of negative
powers of three. For the digit identities and the common carry
see also Mahler \cite[Theorem~5 and Section~6]{mahler27}
and Weaver \cite[Section~7.10]{weaver28}. At fixed total, even the
full canonical endpoint need not recover the word. For example
$(1,7)$ and $(7,1)$ both have $u=8$ \cite[Theorem~3]{mahler36}.

Our Fourier argument uses adjacent exchanges and the division
into black and white points from Tao \cite[Section~7]{tao}.
The binary test following a long black run is related to Wren's
dual criterion \cite[Theorems~A and~B]{wren}.
Retaining the total division time is also important in Syracuse
mixing. For totals within $O(\sqrt{s\log s})$ of $2s$, see the
sum-conditioned estimates of Allikvere \cite[Sections~3--4]{allikvere}
and Leen \cite[Section~3 and the mixing appendix]{leen}.
These concern Fourier decay or the oscillation of the ternary
affine offset among lifts of a residue. Weaver
\cite[Theorem~1]{sumjoint} gives a joint formulation, and Wren
\cite[Theorem~2]{atoms} obtains a lower bound at each ternary
unit in a central window. We test different coordinates, including
the low binary digits of an integer representative of that offset.

The closest comparisons for the residue tests include
\cite{logarithmic,weaver2}. For fixed geometric mean, Weaver
\cite[Theorem~6]{weaver2} obtains decay of individual binary
characters of $u$ at every fixed linear precision below
$s\log_2 3$. Theorems~7 and~11 there treat exact totals
$S=\rho s+o(s)$ and entropy of digit windows, respectively.
An estimate of order $s^{-A}$ for each character separately
would lose a factor of order $2^p$ on inversion to relative
accuracy. The sum in \eqref{eq:absraw} avoids this loss for the
unreduced coordinates.

For the critical mean $\mu=\rho$ and for exact totals $S=\rho s+o(s)$,
Weaver \cite[Section~7.9, Theorem~C]{weaver28} bounds individual
atoms of $W$ and $u$ modulo $2^p$. For the joint law, see
\cite[Section~7.10, Theorem~D, (J5)]{weaver28}. For each $0<d_0<1$
and suitable fixed $0<c_0<\upsilon$, on $c_0s\le\log_2 K\le\upsilon s$
the raw joint atoms are $O(K^{-d_0})$ and the canonical ones
$O(s K^{-d_0})$. Even for $d_0=0.99$, $K^{-d_0}$ exceeds $1/K$
by an exponential factor on this band. We obtain a main term in
each cell, including at totals far from the critical one. Our
argument is ineffective and gives no improvement of the explicit
slopes from mixed moments in \cite[Theorem~1]{weaver} and
\cite[Proposition~4 and (30)]{weaver110}.

For a uniform integer in a translated interval of length $L$,
Mahler \cite[Theorem~1]{mahler389} gives a total variation
estimate for a long string of parities after
$\lfloor\log_2 L\rfloor$ steps. Lean Assurance Lab
\cite[Sections~3--4]{assurance} uses exchanges and the Subspace
Theorem for interior digits and constructs integers with prescribed
continuations. In \eqref{eq:predict} an individual pattern of length
$m$ has an absolute error of order $2^{-m}s^{-A}$ even after
conditioning on $E$, for the particular least representatives
of the compositions. For the translated counts we retain the
exact odd count and both congruences.

Conditional Fourier estimates for restricted families of parity
words appear in \cite{weaver91,weaver132}. For a free block inside
a longer word we prove a version in which a single set of pairs
works for a range of initial exponents. In
Corollary~\ref{cor:conditional} the absolute values and the sum
over an exponentially long frequency interval both precede the
average over the information left unchanged by the exchanges.
This order allows different tests on different fibres. By
Corollary~\ref{cor:freeblock} the block can start with either bit.

\paragraph{Proof outline.}
Section~\ref{sec:coords} represents both congruences by one interval
on a circle. The prescribed real window cuts this interval further.
A sum of absolute Fourier coefficients would suffice. Bounding each
coefficient by an arbitrary negative power of $s$ separately would
lose an exponential factor. Instead we sum positive bounds for
exchanges. Section~\ref{sec:state} encodes the carries of a phase
by a record whose cost is controlled by observing the phase for a
short time after it first leaves a small arc.
Section~\ref{sec:exits} proves the cost estimate when the density
of ones stays in a compact subinterval of $(0,1)$.
Section~\ref{sec:sparse} treats sparse ones by varying the preceding
count. In Section~\ref{sec:geometric} we separate the frequencies
that can give the same record, and take moments on disjoint segments
of a single word. Section~\ref{sec:raw} treats the characters which
detect the common carry. We then remove the conditioning on the
total and prove the conclusions about the future.

\section{A circle with a longer modulus}\label{sec:coords}

Index letters from zero. To a composition associate the word of
length $S$ with ones at $E_0,\ldots,E_{s-1}$. The letter is the parity
of the \emph{input} to a step of $T$. At fixed total the law is uniform
subject to a first one and exactly $s$ ones.

\begin{lemma}[Three pairs]\label{lem:coordinates}
Equations \eqref{eq:raw}--\eqref{eq:canon} give
\[
 NW-MZ=Nu-Mn=B,\qquad Z=n+Nc,\qquad W=u+Mc,\qquad 0\le c<s .
\]
The least positive odd realization and its odd endpoint satisfy
\eqref{eq:actual}. If $-3^{-i}=\sum_{j\ge0}a_{j,i}2^j$ in the $2$-adic integers, then
\begin{equation}\label{eq:digits}
 -3^s\sum_{i=1}^s\sum_{j=0}^{p-1}a_{L_i+j,i}2^j\equiv W\pmod{2^p}.
\end{equation}
\end{lemma}
\begin{proof}
For $i,L\ge1$ we have
\begin{equation}\label{eq:unit}
 2^L[2^{-L}]_{3^i}-3^i[-3^{-i}]_{2^L}=1.
\end{equation}
Indeed let $J$ be the least nonnegative integer congruent to zero
modulo $2^L$ and to one modulo $3^i$. Then $0<J<2^L3^i$, and
the two residues in \eqref{eq:unit}, in order, are $J/2^L$ and
$(J-1)/3^i$. Denote them by $w(i,L)$ and $z(i,L)$.
The same formulas hold at $L=0$.
Multiplication by $2^{E_{i-1}}3^{s-i}$ with $L=L_i$ and summation
give $NW-MZ=B$, hence \eqref{eq:canon}. For \eqref{eq:digits},
write $b_i=\sum_{j=0}^{p-1}a_{L_i+j,i}2^j$.
Truncation gives $z(i,L_i+p)=z(i,L_i)+2^{L_i} b_i$.
Indeed $z(i,L+1)$ reduces to $z(i,L)$ modulo $2^L$ and the
quotient is the next bit. Using \eqref{eq:unit} at the two
precisions gives the integer identity
\[
       w(i,L_i)+3^i b_i=2^p w(i,L_i+p).
\]
Multiply by $3^{s-i}$ and sum. This identifies the raw sum in
\cite[(4.1.1)]{rees} without dropping a carry.

Every parity word of length $S$, including one with leading zeros,
gives one class modulo $N$.
For equal first bits, congruence of the two images modulo $2^{S-1}$
is equivalent to congruence of the inputs modulo $2^S$, since
the multiplier is odd. Induction gives injectivity from the
residues to the words and the cardinalities agree.
For any realization $x$, put $x_i=T^{E_i}(x)$.
Between successive ones there are $e_i-1$ even steps after an odd
step, giving $2^{e_i}x_i=3x_{i-1}+1$. Thus $Nx_s=Mx+B$.
Its integrality condition singles out $x\equiv n\bmod N$.
In particular $n$ is odd and positive. From $x=n$ we have
$x_i<2^{S-E_i}3^i$ by induction. In fact if the previous
integer is at most $2^{S-E_{i-1}}3^{i-1}-1$, then three times
that integer plus one is strictly less than $2^{S-E_{i-1}}3^i$.
Thus $0<T^S(n)<M$ and $T^S(n)=u$. Subtraction gives the common
quotient $c$, with $Z<sN$ term by term.

The positive starts are $n+tN$, $t\ge0$, with endpoints $u+tM$.
The last gap has exactly the prescribed length if and only if this
endpoint is odd. The first such $t$ is zero or one as in
\eqref{eq:actual}. Equivalently, specifying all the gaps, including
an odd endpoint, prescribes one odd class modulo $2^{S+1}$.
\end{proof}

\begin{lemma}[Enlarging both moduli]\label{lem:circle}
Let $w_0\in[0,K)$ be the unique integer satisfying
$n+Nw_0\equiv0\bmod H$ and $u+Mw_0\equiv0\bmod P$. Then
\begin{align}
 X&=\frac{[-(MH)^{-1}B]_{NP}}{NP}=\frac{w_0+n/N}{K},
 &Y&=\frac{[(NP)^{-1}B]_{MH}}{MH}=\frac{w_0+u/M}{K},\label{eq:xy}\\
 KX-Z/N&=KY-W/M=w_0-c,
 &0<Y-X&=\frac{B}{NMK}<\frac{2^{-s}}{K}.\label{eq:compare}
\end{align}
\end{lemma}
\begin{proof}
The two congruences specify $w_0$ modulo coprime $H,P$ since
$N,M$ are units modulo $H,P$, respectively. Put
$n'=(n+Nw_0)/H$, $u'=(u+Mw_0)/P$. Then
$NPu'-MHn'=B$, $0\le n'<NP$ and $0\le u'<MH$.
This proves \eqref{eq:xy}. Use Lemma~\ref{lem:coordinates} and
the bound $2^s(B+N)\le MN$ to obtain \eqref{eq:compare}.
To see the bound, start with the empty word and append one gap.
Writing $N'=2N+v$ with $v\ge0$, we have $B'=3B+N$ and $M'=3M$.
Thus
\[
  2^{s+1}(B'+N')=6\cdot 2^s(B+N)+2^{s+1}v
                       \le 6MN+3Mv=M'N'.
\]
\end{proof}

\subsection{Adjacent exchanges}

We mainly use $Y$. In a pair of adjacent positions $j,j+1$, with
$j\ge1$, exchange $10$ for $01$. If the one is the $i$th one,
then $\Delta B=3^{s-i}2^j$. Put $t=S-j-2$, the number of letters
strictly to the right, and let $r_t$ count the ones in those letters.
Thus $i=s-r_t$ for a mixed pair. The exchange phase for frequency
$k$ on $Y$ is
\begin{equation}\label{eq:zright}
 z_t(k)=\br{\frac{k2^{-p-t-2}}{3^{s+h-r_t}}}.
\end{equation}
Here $\br{x}\in(-1/2,1/2]$ denotes reduction modulo one. In an
expression $\br{k c^{-a}/b^m}$ the inverse is taken modulo $b^m$
before dividing. Formula \eqref{eq:zright} makes sense before the
two letters are revealed, even if they turn out to agree.

Fix $\delta=10^{-5}$. A phase is \emph{white} if its absolute value
exceeds $\delta$, and \emph{black} otherwise. For a deterministic
set $\mathcal T$ of pair starts in read order, with disjoint pairs,
let $\wh_k$ count the white starts in $\mathcal T$ and let $\suc_k$
count those which are also mixed. Write $\theta=(s-1)/(S-1)$.
We use the convention that estimates as $s\to\infty$ start with
$s\ge2$. For comparison, read the free positions $1,2,\ldots$
in order. At an upcoming pair $j,j+1$ put $i=1+\#\{\text{ones before }j\}$
including the initial one in the count. For $X$ the phase is
\begin{equation}\label{eq:zleft}
 \br{\frac{-k3^{-h-i}}{2^{S+p-j}}}.
\end{equation}

\begin{lemma}[Two exchange phases]\label{lem:phases}
For a mixed pair the two displayed phases are the centered changes
in $kY$ and $kX$, respectively. More precisely, put $L=S-j$ and
let $U,V$ denote the balanced residues of $2^{-L-p}$ modulo
$3^{i+h}$ and $-3^{-i-h}$ modulo $2^{L+p}$. There is one integer
$z$ such that
\[
   \Delta Y=U/3^{i+h}+z,\qquad \Delta X=V/2^{L+p}+z .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:swap} below proves the elementary identity
$2^{L+p}U-3^{i+h}V=1$ for these representatives. (Its proof
uses only \eqref{eq:unit}.)
The pair $(2^j V,3^{s-i}U)$ solves
$NP\Delta u'-MH\Delta n'=2^j3^{s-i}$ in the order
$(\Delta n',\Delta u')$. All other solutions differ by
$(NPz,MHz)$, by coprimality. Divide by $NP$ and $MH$.
\end{proof}

\begin{theorem}[A positive estimate for exchanges]\label{thm:band}
Given $\epsilon,A,\gamma>0$ there are $v,C>0$ such that for
all sufficiently large $s$, every total $S\ge(1+\epsilon)s$
and every $h,p$ with $\log_2 K\le vs$, one can choose disjoint
adjacent pairs $\mathcal T$ in the free positions for which
\begin{equation}\label{eq:positive}
 \sum_{1\le |k|\le 2^{vs}}\E \exp(-\gamma\suc_k)\le C s^{-A}.
\end{equation}
The expectation is uniform at fixed $s,S$ and $\suc_k$ uses
\eqref{eq:zright}. The pairs are fixed before drawing the word.
\end{theorem}

We prove Theorem~\ref{thm:band} in Section~\ref{sec:geometric}.
For now we explain why a positive estimate of this form suffices.

\begin{lemma}[Averaging orientations]\label{lem:orient}
On uniform words at fixed $s,S$, take disjoint adjacent pairs
$\mathcal T$ of free positions. Let $\phi$ be a real function of
the word. Assume its increment modulo one on swapping pair $j$
is unchanged by swapping any other pair. Let $\mathcal F_0$ record
the unpaired letters and the number of ones in each pair.
Writing $\Delta_j\phi$ for the change under the swap, we have
\begin{equation}\label{eq:product}
 \big|\E(\e(\phi)\mid\mathcal F_0)\big|=
       \prod_{j\in\mathcal T}|\cos(\pi\Delta_j\phi)|.
\end{equation}
Let $G$ count any selection of pairs for which
$\|\Delta_j\phi\|_{\R/\Z}>\alpha$, where $0<\alpha<1/2$.
For $\gamma(\alpha)=-\log\cos(\pi\alpha)>0$ and any observation
$\mathcal F$ unchanged by all the swaps,
\[
 \big|\E(\e(\phi)\mid\mathcal F)\big|\le
                  \E\big(\exp(-\gamma(\alpha)G)\mid\mathcal F\big).
\]
For $\phi=kY$ one may take $\alpha=\delta$ and $G=\suc_k$.
\end{lemma}
\begin{proof}
On each nonempty fibre of $\mathcal F_0$ the mixed pairs have
independent fair orientations. Every orientation occurs just once
and the other letters are determined. From a fixed word in the
fibre, average over all subsets of pairs to swap. Equal pairs
introduce identical copies and have zero increment. By the
increment hypothesis the conditional average is
\[
                   \e(\phi)\prod_{j\in\mathcal T}
                   \tfrac12(1+\e(\Delta_j\phi)).
\]
This proves \eqref{eq:product}. Every selected factor has absolute
value at most $\cos(\pi\alpha)$. Each fibre of $\mathcal F$ is
a union of these finer fibres, so the triangle inequality proves
the claim. For $kY$ use Lemma~\ref{lem:phases} and the invariance
of the rank under swaps of other pairs.
\end{proof}

Taking $\mathcal F$ trivial and summing over $k$ gives the absolute
Fourier sum needed below. We retain the conditional version for
Corollary~\ref{cor:conditional}.

\subsection{The precision supplied by a finite band}

The usual smoothing argument can be made entirely finite. We record
the constants because an additive discrepancy of order $s^{-A}$
would be of little use at the scales considered here.

\begin{lemma}[Discrete smoothing]\label{lem:smooth}
On a finite probability space let $X_0\in[0,1]$ and $|Y_0-X_0|\le d$.
For an integer $F\ge1$ write
\[
 \sigma=\sum_{0<|k|<F}|\E\e(kY_0)|.
\]
Let $0\le l\le l+u\le1$. Let $D$ contain $\{l<X_0<l+u\}$ and be
contained in $\{l\le X_0\le l+u\}$. For every $\rho>0$,
\[
 |\Prob(D)-u|\le u\sigma+
   \big(2(d+\rho)+1/F\big)(1+\sigma)+\frac{1}{4F\rho^2}.
\]
In particular, if $\sigma\le1$ and $1\le R\le F^{1/3}$,
\begin{equation}\label{eq:smooth}
 |\Prob(D)-u|\le u\sigma+4d+7/R.
\end{equation}
Without a bound on $\sigma$, suppose $d\le1/R$ and
$1\le R\le F^{1/3}$. Allow $X_0$ real and test the fractional
part $\{X_0+b\}$ for any fixed real $b$ in place of $X_0$. Then
\begin{equation}\label{eq:translated}
 |\Prob(D)-u|\le u\sigma+(6/R)(1+\sigma).
\end{equation}
\end{lemma}
\begin{proof}
Set $Q(x)=F^{-2}|\sum_{0\le a<F}\e(ax)|^2$. At the points
$x-j/F$, $0\le j<F$, the sum of $Q$ is one. Indeed, in the
double sum over $a,b$, orthogonality in $j$ retains just $a=b$.
For any shift $c$,
\[
  \left|\E Q(Y_0+c)-1/F\right|\le\sigma/F.
\]
In each row $a$ the off-diagonal entries have distinct frequencies
$a-b$ in the sum for $\sigma$. Also
$Q(x)\le1/(4F^2\rho^2)$ for $\rho\le |x|\le1-\rho$.
This follows by summing the geometric progression and using
$|\e(x)-1|=2|\sin(\pi x)|\ge4\rho$.

Write $H_n(x)=\sum_{0\le j<n} Q(x-j/F)$ for any $n\ge0$.
Then $|\E H_n(Y_0+c)-n/F|\le(n/F)\sigma$. Put $e=d+\rho$,
$n_+=\lceil F(u+2e)\rceil$ and
$n_-=\max(0,\lfloor F(u-2e)\rfloor)$. We have pointwise
\[
 H_{n_-}(Y_0-l-e)-\frac1{4F\rho^2}
 \le\ind_D\le
 H_{n_+}(Y_0-l+e)+\frac1{4F\rho^2}.
\]
For the upper estimate on $D$, any omitted $n_+\le j<F$ has
$-1+\rho\le Y_0-l+e-j/F\le-\rho$. If $n_+>F$ there is already a
whole period. For the lower estimate $n_-\le F$ suffices on $D$.
Off $D$, either $X_0\le l$ or $X_0\ge l+u$. In the first case
$Y_0-l-e-j/F$ lies in $[-1+\rho,-\rho]$ at every retained point,
in the second it lies in $[\rho,1-\rho]$. This proves both bounds.
Take expectations and use $u-2e-1/F\le n_-/F\le u$ and
$n_+/F\le u+2e+1/F$. Taking $\rho=1/R$ gives \eqref{eq:smooth}.
For \eqref{eq:translated} add $b-\lfloor X_0+b\rfloor$ to both
variables. Their difference is unchanged and each Fourier
coefficient gains only a constant phase. Take $\rho=1/R$ in the
first bound and use $1/F\le1/R$ and $R^2/F\le1/R$.
\end{proof}

\begin{proposition}[Fixed-total tests]\label{prop:tests}
For any law on the words of fixed $s,S$, take $\sigma$ from
Lemma~\ref{lem:smooth} with $Y_0=Y$ at the indicated moduli.
Suppose $\sigma\le1$ and $1\le R\le F^{1/3}$.
\begin{enumerate}
\item A pair of classes for $n,u$ modulo $H,P$ has probability
within $\sigma/K+7/R$ of $1/K$. For $p\ge1$ and odd $b$, the
pair for $N_*,y$ has probability within $2(\sigma/K+7/R)$ of $2/K$.
\item Write $J$ for an interval of length $w$ in $[0,1]$.
For the event $D$ in \eqref{eq:window}, or that in
\eqref{eq:actualwindow} with the same parity restrictions,
\begin{equation}\label{eq:slice}
       \big|\Prob(D)-w/K\big|
       \le (w/K)\sigma+4/(2^s K)+7/R.
\end{equation}
\item Use $Y_0$ with moduli $H,1$. For a prescribed $Z\bmod H$
and $Z/N$ or $W/M$ in an interval of length $0\le w\le1$
anywhere on the line, the probability is at most
$(w/H)(1+\sigma)+2(4/(2^sH)+7/R)$.
\end{enumerate}
\end{proposition}
\begin{proof}
For fixed classes $a,b$ solve
$a+Nt\equiv0\bmod H$, $b+Mt\equiv0\bmod P$ with $0\le t<K$.
The class pair occurs precisely when $w_0=t$, equivalently
$t/K\le Y<(t+1)/K$. Use \eqref{eq:smooth} with zero displacement.
For the actual pair and odd $b$ the preimages are
$(a,b)$ and $(a-N,b-M)$ in the two residue groups.
Their second entries have opposite parity, so \eqref{eq:actual}
gives the second estimate.

With both congruences retained, an interval with endpoints
$l,l+w$ gives endpoints $(t+l)/K,(t+l+w)/K$ for $X$ or $Y$.
Its interior forces $w_0=t$, and a hit lies in its closure.
Use \eqref{eq:compare} and \eqref{eq:smooth}.
When $d=j$ is prescribed, translate the classes by $(-jN,-jM)$
before solving for $t$. Since $P$ is even and $b$ is odd, this
already enforces $d=j$. The real interval still tests the same $r$.

For the unreduced version write the left endpoint as $z+v$ with
$z$ integral and $0\le v<1$. The common carry $c$ can only be
$z$ or $z+1$. In the first piece translate by $z$, in the second
by $z+1$, and subtract the corresponding multiple of $N$ in the
congruence. The two closed test intervals can be taken as
$[v,v+w_1]$ and $[0,w-w_1]$, with $w_1=\min(w,1-v)$.
Dropping the carry condition on each piece and adding
\eqref{eq:slice} with $K=H$ proves the assertion even when the
interval ends at an integer.
\end{proof}

\begin{corollary}[Canonical and actual coordinates]\label{cor:canonical}
Theorem~\ref{thm:band} implies Theorem~\ref{thm:odd}, the canonical
part of Theorem~\ref{thm:joint}, Theorem~\ref{thm:window} and
Theorem~\ref{thm:real} at fixed total after decreasing the width.
\end{corollary}
\begin{proof}
Write $u$ for the width in \eqref{eq:positive} with
$\gamma=\gamma(\delta)$. Take $0<v<1$ with $6v\le u$, and put
\[
      F=\lfloor 2^{us}\rfloor+1,\qquad R=2^{2vs}.
\]
Then $R^3\le F$. For each $Q=K2^q\le 2^{vs}$ the orientation
bound gives $\sigma\le Cs^{-A}\le1$ for large $s$.
Apply \eqref{eq:slice} with $w=2^{-q}$ and multiply by $Q$.
The two extra terms cost at most $4\cdot2^{q-s}+7Q/R$,
which is $O(s^{-A})$. This proves both window estimates.
Take $q=0$ and $J=[0,1]$ to obtain the canonical pair. Sum the
two parity branches and then put $H=1$ for the odd endpoint.
For the real projections use $K=H$ in the circle and take
$w=1/P$ in the last two parts of Proposition~\ref{prop:tests}.
\end{proof}

\section{Recording the carries of a right-hand phase}\label{sec:state}

To sum \eqref{eq:positive}, we will compare frequencies on
several segments of one word. On each segment most of the
frequencies must make many exchanges effective. We keep track
of a frequency by the small integers in a recurrence for
\eqref{eq:zright}. Long stretches of zero carries need little
space. The difficulty is to charge the cost of recording their
lengths to the white points which follow them.

\subsection{The grid and its carries}\label{sec:grid}

For the local estimates take independent letters with probability
$\theta$ of a one, $0<\theta<1$. The conditioning on the total
will be performed only once, in Section~\ref{sec:geometric}.
Time now counts pairs, read from the right. Write $a_j$ for
the number of ones in pair $j$, $j\ge1$, and
$A_j=\sum_{i=1}^j a_i$. Thus $a_j\sim\Bin(2,\theta)$ independently.
The following local notation, including $u$ and $H$, is independent
of the coordinate notation of Section~\ref{sec:coords}.

Use initial exponents $u,e\ge0$ and continue the grid after
exhaustion by setting
\[
 M_j=(u-A_j)_+,\qquad N_j=3^{M_j},\qquad
 U_j=N_j z_j,\qquad z_j=\br{k2^{-e-2j}/N_j}.
\]
The inverse inside the brackets is modular. At $N_j=1$ take
$U_j=z_j=0$. The index $j$ refers to the state before the next
pair. The phase is white when $|z_j|>\delta$ and black otherwise.
Write $W(t)$ for the number of white starting points in $[0,t)$.
Since $N_{j+1}\mid N_j$, the grid carries
\begin{equation}\label{eq:state}
 m_j=\frac{4U_{j+1}-U_j}{N_{j+1}}
           =4z_{j+1}-(N_j/N_{j+1})z_j
\end{equation}
are integers. The ratio $N_j/N_{j+1}$ is at most nine, including
at exhaustion, so $|m_j|\le9$. Adjacent black points give $m_j=0$.
For each $i$, $U_0\equiv 4^i U_i\bmod N_i$.

Call $i$ visible if there is an integer $v_i$ satisfying
\begin{equation}\label{eq:lift}
 U_0=4^i(U_i+N_i v_i),\qquad |v_i|\le i+1 .
\end{equation}
This holds before the first white time $L$ with $v_i=0$,
by the zero carries. Any restart after $m$ pairs uses the
parameters $(u-A_m)_+$ and $e+2m$ with the same frequency $k$.

\subsection{A stopping radius}\label{sec:radius}

Request $H$ starting points with at least $3H$ pairs available.
Here $L$ denotes the first white time, taken as infinite if absent.
If $L\ge H$ give the unfinished piece radius $r=2H$ and fee
zero, and stop. Otherwise let $r$ be the first $i\ge L$ with
$i=2L$ or $i$ not visible. Set
\[
 h_r=\lfloor\log_2(r+1)\rfloor,\qquad
 t_r=r+1+h_r,\qquad f_r=\log(r+2).
\]
Pay $f_r$, use $t_r$ pairs and restart with $(H-t_r)_+$ points
requested. Indeed $L\le r\le2L$ and $h_r\le L$ since
$2L+1<2^{L+1}$. Hence $t_r\le 3L+1\le3H$. At a restart
subtract $A_{t_r}$ from $u$ with lower cutoff zero, and add
$2t_r$ to $e$. Let $\Gamma$ be the sum of the fees.

\begin{lemma}[Encoding by a sum]\label{lem:radius}
For a fixed word of increments, let the records be the distinct
pairs of $\Gamma$ and the list of internal carries $m_j$, $j+1<H$,
as $k$ varies. Then
\[
 \sum_{\rm records} e^{-21\Gamma}\le 2,\qquad
 m_j\ne0,\ j+1<H\quad\Longrightarrow\quad\log(j+2)\le2\Gamma.
\]
\end{lemma}
\begin{proof}
There are finitely many possibilities since $k\bmod N_0$ suffices.
On a complete piece give $r$, the single sum $\sum_{i<r}v_i$,
and the carries from $\max(0,r-1)$ through $t_r-1$.
Indeed, among the choices having the same radius, each $v_i$
for $i<r$ is nondecreasing in $U_0$ by \eqref{eq:lift} and
$-N_i/2<U_i\le N_i/2$. Equal sums thus give equal summands.
For $i+1<r$ one recovers $m_i$ from
\[
 N_{i+1}m_i=N_i v_i-4N_{i+1}v_{i+1}.
\]
For fixed $r$ the number of labels is at most
$(2(r+1)^2+1)19^{2+h_r}\le (r+2)^{18}$. Here
$19^{h_r}\le(r+2)^5$ and $3\cdot19^2\le2^{11}$.
Induct on $H$. The unfinished record contributes at most one.
For each complete first radius the contribution including
continuations is at most
\[
 2(r+2)^{-3}\le\frac1{r+1}-\frac1{r+2}.
\]
Summation proves the first bound. For the second, a nonzero
internal carry cannot be internal to the unfinished piece.
Use $1+t_r\le(r+2)^2$ and $1+\sum t_r\le\prod(1+t_r)$ over
all complete pieces.
\end{proof}

For fixed $d,\beta>0$ consider the following estimate with
$b,C>0$ uniform in $d\le\theta\le1-d$, $u,e,H,k$ and
$i\ge0$, for an independent word of any length at least $6H$ letters. We ask that
\begin{equation}\label{eq:observed}
 \E_\theta\left[\ind_{\{r<2H,\ h_r=i\}}e^{-\beta W(t_r)}\right]
                  \le C e^{-bi}.
\end{equation}
Only the first radius is used. This event is partitioned by whether
$4^r$ divides $U_0$. Section~\ref{sec:exits} proves \eqref{eq:observed}
by handling these two cases.

\begin{lemma}[Restarting on fresh letters]\label{lem:renewal}
Suppose the expectation of
$\ind_{\{r<2H\}}\exp(-\beta W(t_r)+2a f_r)$ is at most $c<1$
uniformly in the same parameters. Then for $D\ge3H$ with
at least $2D$ letters,
\[
 \E_\theta\exp(-\beta W(D)+2a\Gamma)\le\frac1{1-c}.
\]
\end{lemma}
\begin{proof}
The unfinished piece contributes at most one. For fixed $r<2H$
the condition that this is the first radius and the entire weight
through $t_r$ are determined by the first $2t_r$ letters.
The suffix is independent, and $D-t_r\ge3(H-t_r)_+$.
Induction on $H$ therefore bounds the remaining contribution by
$c/(1-c)$ after summing over $r$.
\end{proof}

\begin{proposition}[A single observation suffices]\label{prop:single}
Assume \eqref{eq:observed} on $d\le\theta\le1-d$ for a given
$\beta>0$. There is a $C\ge2$ with the following property, uniform
in $u,e$ and the segment length $D$ in pairs. Set $H_0=\lfloor D/3\rfloor$.
There are nonnegative costs $J_k=J_k(x)$ for the segment word $x$
such that
\begin{equation}\label{eq:charge1}
       \E_\theta \exp(-\beta W(D)+2J_k)\le C
                                \qquad(k\in\Z).
\end{equation}
At each fixed $x$ there is a finite list of labels for the integers
$k$, each determining its cost $J$ and all carries $m_j$ with
$j+1<H_0$. We have
\[
 \sum_{\rm labels}e^{-CJ}\le C,\qquad
 m_j\ne0,\quad \lfloor H_0/2\rfloor\le j,\quad j+1<H_0
       \quad\Longrightarrow\quad
 \log(\lfloor H_0/2\rfloor+2)\le C J_k .
\]
\end{proposition}
\begin{proof}
Use $a=b/4$ first. As $f_r\le h_r+1$, summation gives a bound
$C_0=C e^{b/2}/(1-e^{-b/2})$ for the expectation in
Lemma~\ref{lem:renewal}. Replace $a$ by $qa$ with $0<q\le1$.
Convexity and $W(t_r)\ge1$ on completion give the new bound
$e^{-\beta}+qC_0=c<1$ for small enough $q$. Apply
Lemmas~\ref{lem:renewal} and~\ref{lem:radius} with $H=H_0$,
$J_k=qa\Gamma$ and final constant $\max(2,21/(qa),1/(1-c))$.
\end{proof}

\section{Two ways to leave the black region}\label{sec:exits}

We prove \eqref{eq:observed}. If divisibility by $4^r$ fails, the
last time with divisibility is fixed by the initial numerator.
The number of ones up to that time supplies a random exponent
modulo a power of four. If divisibility persists, we use the
distribution of the first crossing of a real barrier. The binary
argument will also apply when $\theta$ tends to zero.

\subsection{Binary digits after an exit}

\begin{lemma}[Fresh digits]\label{lem:digits}
Let $v=3^j u$ modulo $4^{k+1}$, with $u$ of 2-adic valuation zero
or one. For arbitrary fixed nonnegative integers $b_i$ put
\[
 H(j)=\#\left\{0\le i\le k:
 \left|\br{\frac{3^{b_i}v}{4^{i+1}}}\right|>2\delta\right\}.
\]
For $j$ uniform on $4^{k+1}$ consecutive nonnegative exponents,
$\Prob(H(j)<k/4)\le (4/3)(9/10)^k$.
\end{lemma}
\begin{proof}
Write $u=2^e u'$ with $u'$ odd and $e\in\{0,1\}$. For $r\ge0$
we have
\[
       3^{2^{r+1}}=1+2^{r+3}z_r,\qquad z_r\ \text{odd}.
\]
Indeed $3^2=1+8$, and squaring gives the next identity with an
odd coefficient. Thus
$T=4^{k+1}$ is a period, with $3^{T-1}$ representing $3^{-1}$.

Average over $T$ consecutive exponents. For $i\ge2$ translate
$j$ by $2^{2i-e-1}$. The change of numerator $3^{j+b_i}u$
is an odd multiple of $2\cdot4^i$. Thus all earlier tests remain
unchanged, and the $i$th fraction moves by a half turn. At least
one of the two positions passes the test, since $2\delta<1/4$.
For the weight $2^{-H}$, include the tests in increasing order.
Adding each test from $i=2$ onwards multiplies the mean by at most
$3/4$, by averaging the two translated sums.
The final mean is at most $(4/3)(3/4)^k$. To conclude, $4H<k$ implies
$1\le(6/5)^k2^{-H}$, giving the asserted bound.
\end{proof}

\subsection{Binomial exponents on the grid}\label{sec:binary}

\begin{lemma}[Translation under a binomial law]\label{lem:periodic}
Let $X\sim\Bin(n,\theta)$,
$\sigma^2=(n+1)\theta(1-\theta)$, $0<\theta<1$. Then each atom
is at most $1/\sigma$. If $|f|\le1$ on the nonnegative integers
and $f$ has period $T\ge1$, then
\[
 \E f(X)\le T^{-1}\sum_{j<T} f(j)+T/\sigma .
\]
In particular for the tests of Lemma~\ref{lem:digits} with
$u$ any positive integer indivisible by four,
\[
 \Prob(4H(X)<K)\le\tfrac43(9/10)^K+4^{K+1}/\sigma
\]
when $k=K$.
\end{lemma}
\begin{proof}
Put $Y\sim\Bin(n+1,\theta)$. Splitting off one letter gives
\[
 \sigma^2\E[f(X+1)-f(X)]=\E[(Y-(n+1)\theta)f(Y)] .
\]
Cauchy--Schwarz bounds the absolute value on the right by
$\sigma$. Test a tail to get the atom bound. Apply the same
inequality to successive translates and average shifts
$0,\ldots,T-1$ to get the second assertion. Use period $4^{K+1}$
for the last one.
\end{proof}

For fixed $U_0\ne0$ there is just one $t\ge0$ with
$U_0=4^t X_0$, $4\nmid X_0$. Put $i=\lfloor\log_2(t+2)\rfloor$.
Consider $2(t+1)$ independent letters followed by any fixed
future of at least $2K$ letters, $K\ge0$. Write
$\sigma^2=(2t+3)\theta(1-\theta)$.

\begin{lemma}[Digit loss on the grid]\label{lem:digitloss}
The event that all $j\le t$ are visible and $4W(t+K+2)<K$
has probability at most
\[
 \tfrac43(9/10)^K+
 \frac{4^{K+1}+11+2K+2(i+1)}{\sigma}.
\]
\end{lemma}
\begin{proof}
Write $q=A_{t+1}$ and $b_j=A_{t+1+j}-q$, $0\le j\le K$.
Choose $z\ge0$ with
$4^{K+1}\mid X_0+3^u z$, so $4\nmid z$. First suppose
\begin{equation}\label{eq:tiny}
 10^5 |X_0|3^{q+2K}\le 3^u .
\end{equation}
Then $N_{t+1+j}=3^{u-q-b_j}$. The grid congruence gives
$X_0\equiv 4^{j+1}U_{t+1+j}\pmod {N_{t+1+j}}$.
Thus $(X_0+3^uz)/4^{j+1}$ is an integer congruent to
$U_{t+1+j}$ modulo $N_{t+1+j}$. It follows that
\[
 z_{t+1+j}\equiv \frac{z3^{q+b_j}}{4^{j+1}}
        +\frac{X_0}{4^{j+1}N_{t+1+j}}\pmod1 .
\]
The last term has absolute value at most $\delta$. The tests
in Lemma~\ref{lem:periodic} therefore give a lower bound for the
white count, using the same $b_j$ for all prefixes.

It remains to count the $q$ for which \eqref{eq:tiny} fails.
Visibility through $t$ implies
\begin{equation}\label{eq:envelope}
          |X_0|3^q\le 3^u 3^{2(i+1)}.
\end{equation}
Indeed if $i>t$ then $q\le 2(t+1)$ and $|X_0|\le3^u$ suffice.
Otherwise put $l=t-i$. From \eqref{eq:lift},
$4^i|X_0|\le(l+2)N_l$. Since $l+2\le t+2<2^{i+1}\le4^i$,
we have $|X_0|<N_l$. In particular $A_l<u$, even if the
modulus is exhausted later. Use $q-A_l\le2(i+1)$.
By \eqref{eq:envelope} and $10^5<3^{11}$ there are at most
$11+2K+2(i+1)$ exceptional values. Apply the atom bound.
\end{proof}

\begin{corollary}[A long binary exit]\label{lem:long}
Set $K=\lfloor i/512\rfloor$. If $d>0$ and
$d^2\le\sqrt{t+2}\,\theta(1-\theta)$, the event in
Lemma~\ref{lem:digitloss} has probability at most
$(4/3+1104/d)(9/10)^K$. In particular we may use $d=1/2$ if
$\theta\le1/2$ and $\theta\sqrt{t+2}\ge1$.
\end{corollary}
\begin{proof}
Since $2^{16K}\le t+2$, we have
$\sigma\ge d(t+2)^{1/4}\ge d4^{2K}$. Use
$i+1\le512(K+1)$ and $K+1\le4^K$ to bound the numerator of the
error in Lemma~\ref{lem:digitloss} by $1104\cdot4^K$.
\end{proof}

\begin{proposition}[The divisibility branch]\label{prop:binary}
The estimate \eqref{eq:observed} holds upon inserting
$\ind_{\{4^r\nmid U_0\}}$.
\end{proposition}
\begin{proof}
The event is empty if $U_0=0$. Otherwise, with $t,i,K$ as in Corollary~\ref{lem:long}, the compact range
allows a fixed $d>0$, for instance the lower bound for
$\min(\theta,1-\theta)$.
On a complete observation with $4^r\nmid U_0$ we have $r\ge1$.
Visibility at $r-1$ gives $4^{r-1}\mid U_0$ by \eqref{eq:lift}.
Thus $r=t+1$ and $h_r=i$, since $4^t\mid U_0$ and
$4^{t+1}\nmid U_0$. The first white time $L$ can be smaller
than $r$. The cut after $t+1$ pairs is fixed by $U_0$ alone.
If a complete observation is possible, the required $t_r$ pairs
are available. For $4W(t+K+2)<K$, drop the radius condition, retaining visibility
through $t$, and apply Corollary~\ref{lem:long} at each fixed
suffix before averaging it. Since $t_r\ge t+K+2$, the other contribution
is at most $e^{-\beta K/4}$. Both bounds decay exponentially
in $i$, after a constant adjustment.
\end{proof}

\subsection{The mass at a real crossing}

For the remainder of this section suppose $d\le\theta\le1-d$
for fixed $d>0$. Put
\[
 A=-\log4,\quad B=\log3,\quad D_t=At+B A_t,\quad
 \nu=A+2\theta B,\quad L_*=2\log3 .
\]
The increments of $D_t$ have absolute value at most $L_*$ and
variance $2B^2\theta(1-\theta)$ bounded away from zero.
The drift $\nu$ may have either sign or vanish.

\begin{lemma}[Two barrier bounds]\label{lem:barriers}
For $n\ge1$ and $u>0$,
\begin{align*}
 \Prob(D_j>0,\ 1\le j\le n)&\ll n^{-1/2}+|\nu|,\\
 \Prob\left(\max_{1\le j\le n}(D_j-\nu j)<u\right)&\ll(1+u)n^{-1/2}.
\end{align*}
\end{lemma}
\begin{proof}
We prove both estimates with one finite-horizon argument.
Consider independent steps $Y$ with common law, $|Y|\le M$,
mean $d'$ and variance at least $2r>0$. Write $p_t(x)$ for the
probability that all the next $t$ positions starting from $x$
are strictly positive. The starting position itself is not tested.
For fixed $n$ let
\[
 h=n^{-1/2},\qquad a=(h+|d'|/r)^{-1},\qquad
 K_0=(1+n|d'|/a)/r ,
\]
and put
\[
 F_t(x)=t(x+M)/a+K_0(x+M)(a+M-x).
\]
For $0\le x\le a$ the expected increment of the quadratic factor
is $(a-2x)d'-\E Y^2\le-r$, since $a|d'|\le r$. Hence
$\E F_t(x+Y)+1\le F_t(x)$ for $0\le t\le n$.

We claim $tp_t(x)\le F_t(x)$ on $0\le x\le a+M$ for $t\le n$.
This is clear for $t=0$ and for $x\ge a$. In the remaining range
the inductive bound gives
\[
 (t+1)p_{t+1}(x)
 \le 1+\E\big[{\bf1}_{x+Y>0}\,t p_t(x+Y)\big]
 \le 1+\E F_t(x+Y)\le F_{t+1}(x).
\]
Here $F_t$ is nonnegative even on $[-M,0]$. Consequently for all
$x\ge0$, using the trivial bound for $x>a+M$,
\[
 p_n(x)\le (x+M)\left(a^{-1}+\frac{K_0(a+M)}{n}\right)
 \ll_{M,r}(x+M)(h+|d'|).
\]
Indeed $a h\le1$ and $1+M/a\le 1+M(1+M/r)$.
Take $x=0$, $Y=D_1$ for the first estimate and $x=u$,
$Y=\nu-D_1$ for the second, with jump bounds $L_*$ and $2L_*$
respectively. The variance is $2B^2\theta(1-\theta)$ in both
cases.
\end{proof}

\begin{lemma}[Exit atoms]\label{lem:atoms}
Let $z\ge0$ and $m\ge2$. For any $t\ge m$ and integer $l$, the
probability that $D$ first strictly crosses $z$ at $t$ and
$A_t=l$ is $O_d(m^{-1}+|\nu|/\sqrt m)$.
\end{lemma}
\begin{proof}
Reverse the last $\lfloor m/2\rfloor$ pairs. Their partial sums
in the reversed order are strictly positive, since $D_t>z$ and
all earlier heights are at most $z$. The first barrier bound
gives probability $O_d(m^{-1/2}+|\nu|)$. Given those pairs,
the independent remaining letters, at least $m$ in number,
must have a specified total. This costs $O_d(m^{-1/2})$
by Lemma~\ref{lem:periodic}.
\end{proof}

\subsection{The real branch on the grid}\label{sec:realgrid}

Here we use the first of the two external Diophantine theorems.
By Bondareva, Luchin and Salikhov \cite[Theorem~1, p.~18]{bls}
there is an $H_*$ such that for all $a,b,c\in\Z$ with
$H'=\max(|a|,|b|)>H_*$,
\begin{equation}\label{eq:bls}
        |a\log 2+b\log 3+c|>(H')^{-4.116201}.
\end{equation}
Take an integer $k_*>H_*$, $k_*\ge1$. For every nonzero pair
$(a,b)$ the height $k_*H'$ of $(k_*a,k_*b)$ exceeds $H_*$.
Set the constant term to zero, weaken the exponent to five
and divide by $k_*$. This gives, with $C=k_*^6$,
\begin{equation}\label{eq:weaklogs}
 1\le C\,|a\log2+b\log3|\max(|a|,|b|)^5
           \qquad (a,b\in\Z,\ (a,b)\ne(0,0)).
\end{equation}
Only this homogeneous estimate is needed below. In
Lemma~\ref{lem:markedmass} the exponent five leaves the positive
margin $24-4\cdot5=4$ in the separation of candidates.

Write $i=h_r$. For $i\ge33$ put
\[
 n=\lfloor(i-1)/32\rfloor,\quad v=2^n,\quad h=v^{16},\quad
 m=h^2,\quad Q=2^{34},\quad w=hv.
\]
Thus $m\le L\le r\le Qm$ on a complete observation.
Indeed $r+1\ge 2^i$ and $2L\ge r$, so $L\ge 2^{i-1}$, while
$r<2^{i+1}\le Qm$.

\begin{lemma}[Real crossing on the grid]\label{lem:realgrid}
Suppose $r<2H$ and $4^r\mid U_0$. Put $Y_j=z_0 e^{D_j}$.
Then $z_0\ne0$ and, for the above large $i$, $L$ is the
first strict crossing by $D_t$ of $z=\log(\delta/|z_0|)\ge0$.
White points through $r$ are precisely the $j$ where $|Y_j|$
has distance greater than $\delta$ from the integers. If the
increments following $L$ first reach height $12n\log4$ at some
$j\le h$, then $L+j\le r$.
\end{lemma}
\begin{proof}
For $j\le r$ the congruence of the numerators gives
$U_0=4^j(U_j+N_j b_j)$ with $b_j\in\Z$. Thus
$Y_j=(z_j+b_j)3^{(A_j-u)_+}$, congruent to $z_j$ even after
exhaustion. Whiteness at $L$ forces $z_0\ne0$. For $j<L$,
$U_0=4^j U_j$ by blackness, so $N_j>1$ and $Y_j=z_j$.
This proves the crossing assertion. If $L+j>r$ then $r<2L$.
The exit overshoot gives $|Y_L|\le3\delta$, whence
$|Y_r|\le3\delta\cdot4^{12n}\le m\le r$. This would give
$|b_r|\le r+1$ and visibility at $r$, a contradiction.
\end{proof}

\begin{lemma}[A finite cover from rounded multiples]\label{lem:marked}
Let $a_0=1$, $0<a_{j+1}\le9 a_j$ and
$a_{12n}\ge4^{12n}$. For $|x|\le3\delta$ put
$W_x=\#\{0\le j\le12n:|\br{a_jx}|>\delta\}$.
All $x$ with $20W_x\le n$ can be grouped under at most $v^2$
labels. Each group has diameter at most $v^{-24}$.
\end{lemma}
\begin{proof}
With any fixed rule for nearest integers let $b_j$ be a nearest
integer to $a_jx$. Record
\[
 b_{j+1}-\operatorname{round}((a_{j+1}/a_j)b_j).
\]
This integer has absolute value at most $6$, and is zero if both
marks are black, by $10\delta+1/2<1$. The record recovers
$b_{12n}$ since $b_0=0$. The diameter bound follows.
Allow $16$ letters and assign weight one to zero and $2^{-10}$
to each other letter. The sum of product weights is at most
$(1+16/1024)^{12n}\le2^n$. A retained record has at most
$2W_x$ nonzero letters and weight at least $2^{-n}$.
\end{proof}

At a candidate crossing $(t,l)$ write
\[
 D(t,l)=At+Bl,\qquad x(t,l)=\delta\exp(D(t,l)-z).
\]
Take $m\le t\le Qm$, $t<H$, $|l-2\theta t|\le w$ and
$z<D(t,l)\le z+B$. In particular $\delta<x(t,l)\le3\delta$.
Give the pair its first-crossing probability, including $A_t=l$.
For an actual real exit this value of $x$ equals $|Y_t|$.

\begin{lemma}[Mass of the marked candidates]\label{lem:markedmass}
Under \eqref{eq:weaklogs}, for any sequence as in
Lemma~\ref{lem:marked}, the total probability of candidates
with $20W_{x(t,l)}\le n$ is $O_d(v^{-1})$ for all sufficiently
large $n$, uniformly in $d\le\theta\le1-d$.
\end{lemma}
\begin{proof}
For two candidates in the same group we have
$\delta|D(t,l)-D(t',l')|\le|x(t,l)-x(t',l')|\le v^{-24}$
and $|l-l'|\le1+2|t-t'|$. If the candidates are distinct and
$|t-t'|<v^4$, the exponent pair $(-2(t-t'),l-l')$ is nonzero
of height at most $3v^4$. This would give
$\delta v^4\le243 C$ by \eqref{eq:weaklogs}.

By Lemma~\ref{lem:atoms}, the mass at a pair is $O_d(U)$,
$U=m^{-1}+|\nu|/h$. Here $Uv^4\le4$ and
\[
 U|t-t'|\le Q+(B+2Bw)/h\le (Q+6)v
\]
by the height strip. Consecutive times in one group are separated
by at least $v^4$. Thus its size times $U$ is at most
$(Q+10)/v^3$. Apply Lemma~\ref{lem:marked}.
\end{proof}

\begin{proposition}[The real branch]\label{prop:real}
Under \eqref{eq:weaklogs}, \eqref{eq:observed} holds with
$\ind_{\{4^r\mid U_0\}}$ inserted.
\end{proposition}
\begin{proof}
We may take $i$ large and assume that there is a complete
observation on this branch at scale $i$. By Lemma~\ref{lem:realgrid}
the threshold $z=\log(\delta/|z_0|)$ is then defined, nonnegative
and fixed by the initial grid. At any $t<H$, $t\le Qm$, discard deviations
$|A_t-2\theta t|>w$. With tilt $\pm1/h$, the centered moment
is at most $e^{4Q}$. Indeed for $|a|\le 1/2$ we have
$\E e^{a(A_t-2\theta t)}\le\exp(4t\theta a^2)$ by
$1+y\le e^y$ and $e^a\le1+a+2a^2$.
The total cost is at most $2(Qm+1)e^{4Q-v}=O(v^{-1})$,
using $v^{33}\le 33^{33}e^v$. We may assume there is at least one
candidate. Its height strip and $z\ge0$ imply $\nu h\ge-Bv$.

It suffices to charge $e^{-\beta n/20}$ for paths with
$20W(t_r)>n$. Let $\mathcal E$ be the remaining event on this
branch at scale $i$, after the deviation exclusions. For each
candidate $(t,l)$ let $C_{t,l}$ be the event that $D$ first
strictly crosses $z$ at $t$ and $A_t=l$. This depends only on the
first $t$ pairs. Since $h\le m\le t<H$, we have $t+h<2H$,
and at least $3H$ pairs are available.

On a word $y$ of $h$ pairs let $D'$ be the walk starting afresh
from zero. If it reaches $12n\log4$ by $h$, let $j_q$ be its
first time at or above $q\log4$, $0\le q\le12n$. The positive
jumps are at most $\log(9/4)<\log4$, so these times are strictly
increasing and $a_q=\exp D'_{j_q}$ satisfies
$4^q\le a_q\le(9/4)4^q$, $a_0=1$. In particular
$a_{q+1}/a_q\le9$. Let $\mathcal B_{t,l}$ consist of those
$y$ that miss the last level or reach it with $20W_{x(t,l)}\le n$
for this sequence. At the actual crossing $t=L$, if the last level
is reached, Lemma~\ref{lem:realgrid} gives $t+j_q\le r$ and
$|Y_{t+j_q}|=x(t,l)a_q$ at each mark. Thus
$W_{x(t,l)}\le W(t_r)$. In either case the suffix of a path in
$\mathcal E$ belongs to $\mathcal B_{t,l}$.

Dropping all further restrictions on the radius, we obtain
\[
 \Prob(\mathcal E)\le
 \E_y\sum_{t,l}\Prob(C_{t,l})\,\ind_{\mathcal B_{t,l}}(y) .
\]
Indeed, at each fixed $t$ the next $h$ pairs are independent of
$C_{t,l}$. Their law is the same for every cut, so the finite sum
can be taken inside one expectation. This uses no independence
between overlapping suffixes and no conditioning on $r$.

If the future walk $D'$ does not reach $12n\log4$ by $h$, use
the trivial bound one on the sum of the disjoint first-crossing
probabilities. In this case $D'_j-\nu j<40v$ for $j\le h$, so
the second barrier estimate bounds the probability of such a
future by $O_d(v/\sqrt h)=O_d(v^{-1})$. Otherwise
Lemma~\ref{lem:markedmass} bounds the inner sum by $O_d(v^{-1})$
for this fixed $y$. The combined estimate
$O_d(1/v)+e^{-\beta n/20}$ implies the assertion by the choice
of $n$, with the trivial bound one at the excluded small scales.
\end{proof}

\begin{corollary}[Compact costs on the right]\label{cor:compact}
Under \eqref{eq:weaklogs}, for each $d,\beta>0$ and
$d\le\theta\le1-d$ the moment \eqref{eq:charge1} and both label
bounds of Proposition~\ref{prop:single} hold uniformly in the
initial grid and the segment length.
\end{corollary}
\begin{proof}
Add Propositions~\ref{prop:binary} and~\ref{prop:real}, and
apply Proposition~\ref{prop:single}.
\end{proof}

\section{A uniform cost estimate for sparse ones}\label{sec:sparse}

When $S/s$ is unbounded, $\theta$ can be arbitrarily small.
The probability of a mixed pair is $2\theta(1-\theta)$. We have
to afford a discount proportional to $\theta$ at a white point,
with constants independent of $\theta$. We retain the grid of
Section~\ref{sec:grid}, with arbitrary $u,e,k$, and use
$0<\theta\le1/8$. For each white point $t$, let $\ell_t$ be
the length of the immediately preceding black run, truncated
at time zero. Use the cost
\begin{equation}\label{eq:sparsecost}
 \cost(H)=W(H)+\sum_{\substack{0\le t<H\\ t\ {\rm white}}}
                         \log(1+\ell_t).
\end{equation}
An unfinished run incurs no cost. Proposition~\ref{prop:sparsegrid}
below controls the exponential moment of $\theta\cost(H)$.
For very long runs the variation in their own number of ones
suffices. For intermediate lengths we also vary the count in
a preceding interval.

\subsection{Changing a preceding total}\label{sec:neighbors}

Locally in this section write $\rho=9/10$. At scale $K\ge1$ take
\[
 T=4^{K+1},\qquad d=T^2,\qquad l=T^8,\qquad
 B=\lceil T^4/\theta\rceil,\qquad R=B+d+l+K .
\]
Observe $R$ pairs from any initial grid. Ignore the colours in
the first $B$ pairs and call their total $a$. From time $B$
start a new clock with initial exponents $(u-a)_+$ and $e+2B$.
Fix the increments on this second clock, with partial sums $A_j'$.
Define two events, both tested on the second clock.
\begin{itemize}
\item $\mathcal B$ occurs if the first white point $t$ belongs to
$[d,d+l)$, the last $d$ increments up to and including $t$
are zero and $[t,t+K]$ contains fewer than $K/4$ white points.
\item $\mathcal G$ occurs if $[0,d+l)$ contains a white point.
\end{itemize}
It matters that $\mathcal G$ asks for just one white point. The
two events can overlap.

\begin{lemma}[A common exit numerator]\label{lem:neighbor}
If $a$ gives $\mathcal B$, every total within $2T$ of $a$ gives
$\mathcal G$. In any interval of radius $T$, there are at most
$4T\rho^K$ totals giving $\mathcal B$.
\end{lemma}
\begin{proof}
Fix such an $a$ with first white point $t$. Put
$X=U_{t-1}(a)$ and $v=(u-A'_{t-1})_+$. On the last $d$
steps the modulus is constant at $3^{(v-a)_+}$. The first $d-1$
of them have zero carry, so
\begin{equation}\label{eq:smallnumerator}
  10^5\,4^{d-1}|X|\le 3^{(v-a)_+}.
\end{equation}
Also $4\nmid X$, since otherwise $X/4$ would already be the
centered numerator at $t$, making that point black.

For a second total $b$ with $|a-b|\le2T$, suppose all points
before $t$ are black. The same bound \eqref{eq:smallnumerator}
holds with $b$ and its own numerator. The two numerators agree
modulo the smaller modulus, since both represent the same $k$
times the same inverse power of two. The ratio of moduli is at
most $3^{2T}$. As $2T+2K\le d-1$, both absolute values are
strictly below half the smaller modulus. Thus the numerators
are equal. Now $t$ must be white, since another black point
would give zero carry and $4\mid X$. This proves the first
assertion. If $b$ gives $\mathcal B$ as well, comparison at the
earlier first white time shows that the two times coincide.

Consequently all bad totals in the stated interval have the
same $t$ and $X$. Choose $z\ge0$ with $T\mid X+3^v z$, so
$4\nmid z$. For each bad total $b$, \eqref{eq:smallnumerator}
and $X\ne0$ give $v\ge b$ and
\[
         10^5 |X|3^{b+2K}\le 3^v .
\]
Use the calculation following \eqref{eq:tiny}, starting at
$t-1$, now with $q=b$ and $b_j=A'_{t+j}-A'_{t-1}\le2K$.
Indeed the step to $t$ adds zero. The tests with numerators
$z3^{b+b_j}$ and denominators $4^{j+1}$ give a lower bound
for the white count on $[t,t+K]$. Extend the interval of at most
$2T+1$ possible exponents to three complete periods. Apply
Lemma~\ref{lem:digits} to obtain $3T\cdot(4/3)\rho^K$.
\end{proof}

\begin{lemma}[Comparison of totals]\label{lem:change}
With the fixed future above, average over the first $B$ pairs.
Then
\[
   \Prob(\mathcal B)\le8\rho^K\Prob(\mathcal G),\qquad
   \E\exp\{c\ind_{\mathcal B}-\rho^K\ind_{\mathcal G}\}\le1,
   \qquad c=1/32.
\]
\end{lemma}
\begin{proof}
Write $n=2B$, $m=n\theta$, and $\pi_j=\Prob(a=j)$.
Each $a$ has at least $T$ neighbors $b$ with
$|b-a|\le T$ and $\pi_a\le2\pi_b$, counting $a$ itself.
In fact, take $T$ successive values from $a$, increasing for
$a\le m$ and decreasing otherwise. Both choices stay in $[0,n]$
because $m\ge4T^2$ and $\theta\le1/2$.
Using
\[
 (j+1)(1-\theta)\pi_{j+1}=(n-j)\theta\pi_j
\]
each step retains at least $1-1/(2T)$ of the preceding mass.
For an upward step with $j+1\le m+T$, the loss in the numerator
of the ratio is at most $T$ whenever it is positive, and then
$(j+1)(1-\theta)\ge m/2$. For a downward step to $j\ge m-T$,
a positive loss forces $j<m$, hence $(n-j)\theta\ge m/2$,
and the numerator loss is again at most $T$. Iterate and use
$(1-1/(2T))^T\ge1/2$.

Sum $\min(\pi_a,2\pi_b)$ over bad $a$ and good $b$ at distance
at most $T$. By Lemma~\ref{lem:neighbor} the row at $a$ contributes
at least $T\pi_a$ and the column at $b$ at most
$8T\rho^K\pi_b$. This proves the probability comparison.
For $0\le x\le1/2$, $0\le y\le1$, we have
$e^{x-y}\le (1+2x)(1-y/2)\le1+2x-y/2$.
Take $x=c\ind_{\mathcal B}$ and $y=\rho^K\ind_{\mathcal G}$.
\end{proof}

\subsection{Counting all starting positions}

Work on a word of $D\ge2H$ pairs. Fix an integer $M\ge H$.
Call a scale $1\le K\le M$ active if $\theta T^{10}\le1$.
Let $Q_K$ count the white $t<H$ such that
\begin{itemize}
\item $t\ge d+l$ and $[t-d-l,t)$ is black,
\item $a_{t-d+1}=\cdots=a_t=0$,
\item $[t,t+K]$ contains fewer than $K/4$ white points.
\end{itemize}
These tests fit because $K\le d\le t$. Set
$Q=\sum_{K\ {\rm active}}(K+1)Q_K$. This quantity includes
every qualifying observation, regardless of the places where
we may later cut the word.

\begin{lemma}[A sliding count]\label{lem:sliding}
For $0<\theta\le1/8$, uniformly in the initial grid,
\begin{equation}\label{eq:sliding}
 \E\exp\{(c\theta Q-200\theta W(D)-20c)/20\}\le1 .
\end{equation}
\end{lemma}
\begin{proof}
For each active $K$ use all starts $s\ge0$ with $s+R\le D$.
Put $Z_s=c\ind_{\mathcal B_s}-\rho^K\ind_{\mathcal G_s}$ for
the test starting at $s$, with its entering grid determined by
the first $s$ pairs. Given this past, integrate the future in
Lemma~\ref{lem:change} to obtain $\E(e^{Z_s}\mid\mathcal F_s)\le1$,
where $\mathcal F_s$ contains exactly the first $s$ pairs.
Within each residue class modulo $R$, integrate from the last
window back. The exponential of the sum in that class has mean
at most one. Average over the $R$ classes by convexity to get
\[
        \E e^{Y_K}\le1,\qquad Y_K=R^{-1}\sum_s Z_s.
\]
Empty classes are included. The tests in different classes need
not be independent.

For a point $t$ counted in $Q_K$ take an integer
$m\in(t-d-l,t-d]$. When $m\ge B$, the window start $s$, the
second origin $m$ and the first white time on that clock satisfy
\[
 s=m-B,\quad t-s=B+(t-m),\quad d\le t-m<d+l,\quad
 s+R=m+d+l+K\le t+l+K\le2t\le D .
\]
Thus $\mathcal B_s$ occurs. Two counted points are more than
$d+l$ apart, since the earlier white point cannot belong to the
later black past. Their sets of $l$ choices of $m$ are disjoint.
All choices are nonnegative, so discarding $m<B$ loses at most
$B$ in total. Hence $lQ_K\le B+\sum_s\ind_{\mathcal B_s}$.
Conversely a white witness for $\mathcal G_s$ can serve at most
$d+l$ starts. Thus
\[
 lQ_K\le R+\sum_s\ind_{\mathcal B_s},\qquad
 \sum_s\ind_{\mathcal G_s}\le 2l W(D).
\]
Set $w_K=\theta(K+1)R/l$. Since $\theta R\le T^4+4\le5T^4$,
\[
 \sum_{K\ {\rm active}}w_K\le 5\sum_{K\ge0}(K+1)2^{-K}=20,\qquad
 \sum_{K\ge0}(K+1)\rho^K=100 .
\]
The two counts now give
$c\theta Q-200\theta W(D)-20c\le\sum_{K\ {\rm active}}w_K Y_K$.
Apply convexity with weights $w_K/20$ and the remaining mass
at zero.
\end{proof}

\subsection{Restarting after the test}

The next estimate uses a fixed discount, independent of $\theta$.
Let $\lambda=\log(10/9)$, $\alpha=\lambda/1024$ and $b=20000$.
We keep the same $D,H,M,Q$.

\begin{lemma}[A renewal estimate]\label{lem:longcost}
For every entering grid and $0<\theta\le1/8$,
\begin{equation}\label{eq:sparserenew}
       \E\exp\{\alpha\cost(H)-bW(D)-Q\}\le 2 .
\end{equation}
\end{lemma}
\begin{proof}
If there is no white point before $H$, the integrand is at
most one. Otherwise let $L<H$ be the first such point, and put
\[
 i=\lfloor\log_2(L+1)\rfloor,\qquad K=\lfloor i/512\rfloor,
 \qquad h=L+1+K .
\]
Observe $h$ pairs. We have $K\le L$, so $h\le D$ and
$D-h\ge2(H-h)_+$. If $K\ge1$, then
$T^{20}=2^{40(K+1)}\le L+1$ and $d+l\le L$.
Give a credit $F=K+1$ if $K$ is active, the last $d$ increments
up to $L$ are zero and $4W(h)<K$. Otherwise set $F=0$.
This depends only on the observation. In the credit case $L$
is counted in $Q_K$, since the preceding points are black.

Restart at $h$ with $(H-h)_+$ requested points and the original
$M$. Denote the quantities on this suffix by primes. Then
\[
 Q\ge F+Q',\qquad W(D)=W(h)+W'(D-h),\qquad
 \alpha\cost(H)\le\lambda(K+1)+\alpha\cost'((H-h)_+).
\]
For the first inequality, a point $t'$ counted on the suffix
at scale $k$ contributes at $h+t'<H$ at the same scale in the
original word. Its entire required black past lies in the suffix
and the active scales are unchanged because $M$ is fixed.
These points are distinct from $L<h$, which accounts for $F$.
We need only this lower bound on $Q$. In particular the proof
does not require $Q$ to be known at the cut. To see
the last inequality add the length of the unfinished black run
to the cost on each prefix. This augmented cost increases by at
most one per step. At $L+1$ it is $1+\log(1+L)\le513(K+1)$,
so at $h=L+1+K$ it is at most $514(K+1)$.
If the cut at $h$ leaves an unfinished black run of length $g$,
the first white point after $j$ further black points incurs an
extra charge $\log(1+g+j)-\log(1+j)\le g$ compared with a fresh
start. All later charges agree. If there is no such white point
there is no extra charge. Thus the original cost is bounded by
the augmented prefix cost plus the original cost of the suffix.
For $h>H$ use $\cost(H)\le\cost(h)$ for the unaugmented cost.
Multiplying by $\alpha=\lambda/1024$ gives the stated bound.

It suffices to bound by $1/2$ the expectation of
\[
 G=\exp\{\lambda(K+1)-bW(h)-F\}\ind_{\{L<H\}},
\]
defined as zero on an unfinished piece. Indeed, split according
to $L<H$. For each fixed $L$ the observed prefix determines this
event, its price and the entering grid for the independent suffix.
Induction on $H$ then gives an upper bound $1+2\E G$.

We have $W(h)\ge1$. If $K\le4W(h)$ or $F>0$, the weight is
at most $(10/9)e^{-b/2}$. Otherwise $K\ge1$, and we can use
this last bound multiplied by $(10/9)^K$. We bound the expected
extra weight, in these units, in two cases.

\emph{Real exit.} Suppose $4^L\mid U_0$. The real value
$z_0 3^{A_L}/4^L$ represents $z_L$ modulo one because $U_0/4^L$ is an integer
congruent to $U_L$ modulo $N_L$ when $A_L\le u$. The case
$A_L>u$ has $z_L=0$ and cannot be white. Since $L>0$, $|z_0|\le\delta$, so
$A_L>L$. For each specified $L$,
\[
 \E e^{A_L/2}=(1+\theta(e^{1/2}-1))^{2L}\le e^{L/4}.
\]
Using $(10/9)^K\le e^{L/8}$, we obtain an upper bound
$\sum_{L\ge0} e^{-L/8}\le9$.

\emph{Loss of divisibility.} Suppose $4^L\nmid U_0$. All previous
points are visible with zero lift, so $t=L-1$ is the unique
index with $4^t\mid U_0$ and $4^{t+1}\nmid U_0$. It is fixed
before drawing any letters. If $\theta\sqrt{L+1}\ge1$, apply
Corollary~\ref{lem:long} with parameter $1/2$ and then average
over the future. The weighted probability is at most
$4/3+2208<2210$. If $\theta\sqrt{L+1}<1$, then
$\theta T^{10}\le1$. Absence of credit requires a positive
increment in the last $d$ pairs before or reaching $L$.
Without any conditioning on the exit, its probability is at
most $2d\theta$ by the first moment. Now
$(10/9)^K 2d\theta\le2T^3\theta\le2$.
There is at most one $L$ for this entire case.

Together these give
$\E G\le (10/9)e^{-b/2}(1+9+2210)\le1/2$, as required.
\end{proof}

\begin{proposition}[The sparse grid estimate]\label{prop:sparsegrid}
Let $0<\theta\le1/8$, $D\ge2H$, $\beta>0$ and
$q=\min(1/64,\beta/1000)$. Then for every grid
\[
 \E\exp\{-\beta\theta W(D)+qc\alpha\theta\cost(H)\}
      \le4\exp(1).
\]
\end{proposition}
\begin{proof}
Take $M=H$. Form a convex combination of the exponents in
\eqref{eq:sparserenew} and \eqref{eq:sliding}, with respective
weights $qc\theta$ and $20q$, putting the unused mass at zero.
The two terms involving $Q$ cancel exactly. The combination is
\[
 qc\alpha\theta\cost(H)-825q\theta W(D)-20qc .
\]
Since $825q\le\beta$ and $20qc\le1$, the requested exponent is
at most one plus this combination. Convexity gives the stated
bound, using $1+2+1=4$.
\end{proof}

In particular, if $H_0=\lfloor D/3\rfloor$ and $a=qc\alpha/2$,
the sparse analogue of \eqref{eq:charge1} is
\begin{equation}\label{eq:charge2}
  \E_\theta\exp(-\beta\theta W(D)+2J_k)\le4\exp(1),\qquad
                  J_k=a\theta\cost(H_0).
\end{equation}
The factor $\theta$ in $J_k$ means that a single record may be
too cheap to distinguish many frequencies. We deal with this
in the next section by using several records inside one segment.

\section{Summing over frequencies on one word}\label{sec:geometric}

We will apply the two local moment estimates on disjoint segments
of geometrically decreasing lengths. On a fixed segment we first
bound a high moment summed over frequencies. For compact densities
a single carry record identifies the frequency. In the sparse range
the segment can be much longer than the length necessary for this
identification. Counting records on several short parts compensates
for the factor $\theta$ in \eqref{eq:charge2}.

\subsection{When do the carries identify a frequency?}\label{sec:compact}

On a fixed word of pairs, write
\begin{equation}\label{eq:generic}
 z_j(k)=\br{\frac{k2^{-E_j}}{3^{M_j}}},
 \qquad M_j=(u-A_j)_+,\qquad E_j=e+2j .
\end{equation}
Here $E_j$ denotes a local inverse exponent. In a segment of
\eqref{eq:zright}, $u$ is the remaining number of ones plus $h$,
and $e$ the number of letters already read plus $p+2$.
For $i<j$ put $A_0=3^{M_i}$, $C_0=2^{E_j}$ and $R=2^{E_j-E_i}$.

\begin{lemma}[Finite frequency separation]\label{lem:finitesep}
Suppose $i<j$ and the carries of $k,k'$ agree on $[i,j)$.
If $|k'-k|<A_0<R$ then $k=k'$.
For each integer $r\ge1$ there also exists an integer $T_r\ge1$
such that $k=k'$ whenever, for some integer $P_0>T_r$,
\[
 |k'-k|\le P_0,\quad P_0^2\le A_0,\quad P_0^3\le R,\quad
                         2A_0 C_0\le P_0^r.
\]
\end{lemma}
\begin{proof}
Write $x_\ell(k)=3^{M_\ell}z_\ell(k)$ as in Section~\ref{sec:grid}.
This integer represents $k2^{-E_\ell}$ modulo $3^{M_\ell}$, with
$-3^{M_\ell}<2x_\ell(k)\le3^{M_\ell}$.
Subtract the recurrences \eqref{eq:state} for the two frequencies. With
$Z_0=x_j(k)-x_j(k')$ and $D_0=k'-k$ we obtain
\[
   R Z_0=x_i(k)-x_i(k'),\qquad
   R |Z_0|<A_0,\qquad A_0\mid C_0 Z_0+D_0 .
\]
This proves the first assertion since then $Z_0=0$.

We now use the second external Diophantine theorem, a consequence of Schlickewei's
Subspace Theorem for the places $\infty,2,3$ in the form stated by
Bilu \cite[Theorem~2.3, p.~4]{bilu}. Let $X_1,X_2$ be
distinct nonzero integers and $H_0=\max(|X_1|,|X_2|)$. Suppose
$2^a,3^b$ divide $X_1$ and $2^c,3^d$ divide $X_2$, with
$a,b,c,d$ nonnegative integers. Whenever
\begin{equation}\label{eq:s23}
       (|X_1|\,|X_1-X_2|)^r H_0\le (2^a 3^b 2^c 3^d)^r,
\end{equation}
the pair lies on one of finitely many lines, uniformly in the
powers of the two bases. Indeed take $X_1,X_1-X_2$ at infinity
and the coordinate forms at 2 and 3. The forms at each place are
linearly independent. The product over the three places is at most
\[
 \frac{|X_1|\,|X_1-X_2|}{2^a3^b2^c3^d}\le H_0^{-1/r}.
\]
Both the forms and the exponent are fixed for each $r$. Clearing
denominators on each rational line containing such a pair gives
$a'X_1=b'X_2$ with $a'b'\ne0$ and $a'\ne b'$. Thus
$(b'-a')X_1=b'(X_1-X_2)$ and $|X_1|\le |b'|\,|X_1-X_2|$.
Take $T_r\ge1$ larger than all these $|b'|$.

If $0<|D_0|\le P_0$, take
$X_1=C_0 Z_0+D_0$, $X_2=C_0 Z_0$. We have $Z_0\ne0$ by
divisibility and $X_1\ne0$ since $C_0\ge R>|D_0|$. Now
$|X_1|\le 2C_0|Z_0|$ and $H_0\le 2A_0C_0$. Take
$2^a=3^d=1$, $3^b=A_0$ and $2^c=C_0$. Since $P_0\ge2$,
\[
 (2|D_0|)^r\,2A_0 C_0
       \le (2P_0^2)^r\le R^r .
\]
Consequently \eqref{eq:s23} holds, since
\[
 (|X_1|\,|D_0|)^r H_0
 \le (C_0|Z_0|)^r(2|D_0|)^r\,2A_0C_0
 \le (C_0|Z_0|R)^r < (C_0A_0)^r .
\]
But $A_0\le|X_1|\le T_r|D_0|<P_0^2$, a contradiction.
\end{proof}

\begin{lemma}[Separation]\label{lem:separate}
Suppose $i<j$, $M_j\ge0$, $M_i\ge\sigma s$,
$F=E_j-E_i\ge\sigma s$, and $0<v\le\sigma/8$ with $\sigma$ fixed.
For $|k|,|k'|\le2^{vs}$ distinct, the carries in $[i,j)$ cannot
all agree if $s$ is sufficiently large and $M_i+E_j\le C s$
for fixed $C$. The same assertion holds without a bound on $E_j$
when $2^F>3^{M_i}$.
\end{lemma}
\begin{proof}
For $R>A_0$, use $|k'-k|\le2^{vs+1}<A_0$ and
Lemma~\ref{lem:finitesep}. For the bounded-height case let
$t=\lfloor\sigma s/4\rfloor$, $P_0=2^t$.
For $\sigma s\ge16$ we have $\sigma s/8+1\le t$.
In particular $2^{vs+1}\le P_0$, and $2t,3t\le \sigma s$ give
$P_0^2\le A_0$ and $P_0^3\le R$. Choose a positive integer $r$
with $\sigma r/8\ge1+2C$. Then
\[
  2A_0C_0\le 2^{1+2(M_i+E_j)}\le 2^{tr}=P_0^r.
\]
Once $\sigma s/8\ge T_r$ we have $P_0>t\ge T_r$.
All choices are uniform in the segment and in $v\le\sigma/8$.
\end{proof}

\subsection{From discounted costs to moments}

\begin{lemma}[Predictable pairs]\label{lem:predict}
For successive independent pairs of Bernoulli letters of parameter
$\theta$, let the decision to call a pair white use only earlier
pairs. Write $\wh$ for the number of white decisions and $\suc$
for those followed by a mixed pair. For $\gamma>0$ and
$\beta\le2\theta(1-\theta)(1-e^{-2\gamma})$,
\begin{equation}\label{eq:decision}
 \E\exp(\beta\wh-2\gamma\suc)\le1 .
\end{equation}
If $\E\exp(-\beta\wh+2J)\le C$ then
$\E\exp(-\gamma\suc+J)\le(1+C)/2$.
\end{lemma}
\begin{proof}
At a white decision the expected factor given the earlier pairs is
$e^\beta(1-2\theta(1-\theta)(1-e^{-2\gamma}))\le1$, since
$1-\beta\le e^{-\beta}$. At any other decision it is one.
Iterate and then bound the geometric mean of the two exponentials
by their arithmetic mean.
\end{proof}

\begin{lemma}[Two moment inequalities]\label{lem:holder}
On a finite probability space suppose $0\le f\le1$ and
$\E(f e^c)\le C$. For real $r>1$,
\begin{equation}\label{eq:holder}
 (\E f)^r\le C^{r-1}\E(f e^{-(r-1)c}).
\end{equation}
If $q\ge1$ is integral and $x_j(k)\ge0$ on a finite frequency
set, with $\sum_k x_j(k)^q\le L$ for $1\le j\le q$, then
$\sum_k\prod_{j=1}^q x_j(k)\le L$.
\end{lemma}
\begin{proof}
Give each outcome its original weight times $fe^c$ and let $M$
be the resulting mass. When $M>0$, Jensen's inequality for
$t^r$ applied to $e^{-c}$ under the normalized weights gives
$(\E f)^r\le M^{r-1}\E(f e^{-(r-1)c})$. This gives
\eqref{eq:holder}, also immediate for $M=0$. For the second
inequality sum $\prod_j x_j(k)\le q^{-1}\sum_j x_j(k)^q$.
These are the two forms of H\"older's inequality used below.
\end{proof}

\begin{lemma}[Short records]\label{lem:short}
For a black and white path of length $H_0$ use
\eqref{eq:sparsecost}. Let $\cost_i$ be the costs on $q$ successive
blocks of length $L$, each restarted at its first point, with
$qL\le H_0$. Then
\begin{equation}\label{eq:sumcost}
            \sum_{i=1}^q\cost_i\le\cost(H_0).
\end{equation}

For each frequency $k$ in a finite set $\mathcal B$ of nonzero
integers take this coloring from \eqref{eq:generic}, with
$\delta=10^{-5}$.
In local coordinates on each block let $t$ satisfy $0\le t<L-1$.
Suppose for all $k\in\mathcal B$ that
\[
             2|k|< 3^{M_t}<2^{E_{L-1}-E_t}.
\]
For $\lambda\ge12$ and each $i$ we then have
\begin{equation}\label{eq:shortsum}
 \cost_i(k)\ge\log(t+2),\qquad
 \sum_{k\in\mathcal B} e^{-\lambda\cost_i(k)}\le 2 .
\end{equation}

Consequently, if $qa'\ge12+A'$ with $A'\ge0$, then
\begin{equation}\label{eq:shortmoment}
 \sum_{k\in\mathcal B}e^{-a'\cost(H_0;k)}
                      \le 2(t+2)^{-A'} .
\end{equation}
\end{lemma}
\begin{proof}
Each white point is charged at most once and a cut can only
shorten its preceding black run. This proves \eqref{eq:sumcost}.
By Lemma~\ref{lem:finitesep} the carries on $[t,L-1)$ separate
the frequencies from one another and from zero. For a nonzero
frequency at least one of those carries is nonzero. Since black
neighbors have zero carry, there is a white point $j\ge t$ in the
block. The completed lengths $1+\ell$ up through this point add
to $j+1$, and $1+\log(1+\ell)\ge\log(2+\ell)$. Multiplying
$1+(1+\ell)$ over the completed runs gives at least $j+2$.
This proves the lower bound.

At a white point record the two adjacent carries, using the first
carry twice at position zero. At a black point record just its color.
The steps have factors at most 9, so each carry is an integer in
$[-9,9]$. These labels determine all carries internal to the
block. We do not need to recover the outgoing carry from the last point.

For a record prefix with cost $J$ and $g$ trailing black points
give it weight
\[
 e^{-\lambda J}F(g),\qquad F(g)=1+\frac1{1+g}.
\]
The sum of the weights of all one-step extensions is at most the
old weight, since
\[
 F(g+1)+19^2 e^{-\lambda(1+\log(1+g))}F(0)\le F(g).
\]
Indeed $e^\lambda\ge 2^{12}>4\cdot 19^2$ and
$F(g)-F(g+1)=1/((1+g)(2+g))$. Starting with $F(0)=2$
and using $F\ge1$ gives \eqref{eq:shortsum}. For the last claim use
\[
 \sum_{k\in\mathcal B}e^{-qa'\cost_i(k)}
      \le(t+2)^{-A'}\sum_{k\in\mathcal B}e^{-12\cost_i(k)}
      \le 2(t+2)^{-A'}
\]
and apply Lemma~\ref{lem:holder} to $x_i(k)=e^{-a'\cost_i(k)}$,
using \eqref{eq:sumcost}.
\end{proof}

\subsection{A single conditioning for all densities}

Put $n=S-1$, $\theta=(s-1)/n$. Number the free
letters from the right starting at zero. Given $r\ge1$, set
\[
 D_i=\lfloor n/2^{i+2}\rfloor,\qquad
 I_i=[n-4D_i,n-2D_i)\qquad(0\le i<r).
\]
Use every successive disjoint pair in each $I_i$. These intervals
are in order, since $2D_{i+1}\le D_i$. Write
\[
 a_0=\frac{1}{16\cdot 2^{r+1}},\qquad \sigma=a_0/16.
\]
For $s\ge2\cdot 2^{r+1}$ each $D=D_i$ satisfies
\begin{equation}\label{eq:levels}
          64\sigma s=4a_0s\le\theta D\le s .
\end{equation}
Indeed $D\ge n/(2\cdot 2^{r+1})$ and $n\theta=s-1$.

Write $B$ for the number of ones remaining on entry, including
the prescribed one. For a segment word $x$ with $|x|_1$ ones call
the pair $(B,x)$ admissible if
\begin{equation}\label{eq:valid}
        B\le8\theta D+1,\qquad \theta D+|x|_1\le B .
\end{equation}
In the segment use \eqref{eq:generic} with
$u=B+h$, $e=n-4D+p+2$. Let $f_{i,k,B}(x)$ be
$\exp(-\gamma\suc_k)$ for this segment, set to zero off
\eqref{eq:valid}. Denote the
corresponding product on the original word, without discarding
anything, by $g_k$. Below $\E_\theta$ uses independent letters
and $\E_{\rm fix}$ is conditional on exactly $s-1$ free ones.

\begin{lemma}[A maximum over entering counts]\label{lem:aggregate}
Suppose $0<\theta<1$ and $s\ge2\cdot2^{r+1}$. For a finite set
$\mathcal B$ of frequencies suppose
\[
  \sum_{k\in\mathcal B}(\E_\theta f_{i,k,B})^r\le L_0
                \qquad(0\le i<r,\ 0\le B\le s).
\]
Then
\[
 \sum_{k\in\mathcal B}\E_{\rm fix} g_k
       \le 4s\left((s+1)L_0+4r|\mathcal B| e^{-2a_0^2s}\right).
\]
\end{lemma}
\begin{proof}
In the independent word take $B$ to be $s$ less the number of
ones already read, truncated below at zero. Denote this entering
count at $I_i$ by $B_i$ and its word by $w_i$. Require the number of
ones in the prefix at each end of each $I_i$ to differ from its
mean by at most $4a_0s$. These conditions ensure \eqref{eq:valid}
by \eqref{eq:levels}. Indeed $s$ minus the prefix count has mean
$1+4\theta D$ on entry and $1+2\theta D$ on exit, and
$4a_0s\le\theta D$. For a prefix of length $j$
the centered exponential moment at $u=\pm a_0$ is at most
$\exp(2u^2\theta j)$, by $1+y\le e^y$ and
$e^u\le1+u+2u^2$ for $|u|\le1/2$. Thus failure costs at most
$4r e^{-2a_0^2s}$. Denote the good prefix event by $\mathcal G$
and the event of exactly $s-1$ free ones by $\mathcal H$.
On $\mathcal H$ the segment formula agrees with \eqref{eq:zright}.
Extend $g_k$ by zero off $\mathcal H$. Pointwise we have
\[
 \ind_{\mathcal H}g_k\le
       \prod_{i<r} f_{i,k,B_i}(w_i)+\ind_{\mathcal G^c}.
\]
The product retains the local admissibility indicators. We can now
average it under the independent law without conditioning on
$\mathcal G$ or $\mathcal H$.

Put $x_{ik}=\max_{0\le B\le s}\E_\theta f_{i,k,B}$.
The count $B_i$ and all earlier factors are known on entry to
$I_i$, while $w_i$ is independent of that past. Integrating the
segments in reverse order, and then taking moments, gives
\[
 \E_\theta\prod_{i<r} f_{i,k,B_i}(w_i)\le\prod_{i<r}x_{ik},
 \qquad
 \sum_{k\in\mathcal B}x_{ik}^r
 \le\sum_{B=0}^s\sum_{k\in\mathcal B}(\E_\theta f_{i,k,B})^r
 \le(s+1)L_0 .
\]
The maximizing count may depend on $k$. Lemma~\ref{lem:holder}
now gives $\sum_{k\in\mathcal B}\prod_{i<r}x_{ik}\le(s+1)L_0$.

Finally $s-1=n\theta$ is a binomial mode by the ratio of consecutive
masses. Markov's inequality places at least half the mass on
$0,\ldots,2s-1$, so $\Prob_\theta(\mathcal H)\ge1/(4s)$.
Divide the summed pointwise estimate once by this probability.
Both losses are independent of $S$.
\end{proof}

\subsection{Assembly of the right-hand estimate}

\begin{proposition}[From local costs to a linear band]\label{prop:exchange}
Assume the estimates of Corollary~\ref{cor:compact} and
Proposition~\ref{prop:sparsegrid}, and the finite-line consequence
\eqref{eq:s23} of the Subspace Theorem. Then for
every $\epsilon,A,\gamma>0$ there are $r\ge2$ and $v>0$ giving
\eqref{eq:positive} from the right at all sufficiently large $s$,
all $S\ge(1+\epsilon)s$ and every $\log_2 K\le vs$.
\end{proposition}
\begin{proof}
In the compact range the logarithmic height is $O(s)$. In the
sparse range we use only the elementary separation for $R>A_0$
in Lemma~\ref{lem:finitesep} on each short block. We choose the
moment order $r$ first. The exponent in \eqref{eq:s23} is chosen
later in applying Lemma~\ref{lem:separate} and stays fixed as $s$
varies.

Put $A'=A+2$, $\beta_0=1-e^{-2\gamma}$. Use $\theta_0=1/8$ and take
$a,C_s$ in \eqref{eq:charge2} at $\beta_0$. Let
\[
 d=\min\{\theta_0,1/2000,\epsilon/(1+\epsilon)\}.
\]
We have $\theta\le1-d$. Take $C_c$ in \eqref{eq:charge1} at
$d,2d^2\beta_0$. Use \eqref{eq:charge1} if $\theta\ge d$ and
\eqref{eq:charge2} otherwise, writing $\beta'$ for the actual
coefficient of $W$ and $C$ for the applicable constant. In either
case
\[
 \beta'\le 2\theta(1-\theta)\beta_0 .
\]
Indeed the compact coefficient is $2d^2\beta_0$ and the sparse
one is $\theta\beta_0$ with $\theta<1/2$. The grid decision at
each pair uses only earlier pairs, including after exhaustion.
With $f_k=f_{i,k,B}$ we get from Lemma~\ref{lem:predict}
\[
 \E_\theta(f_k e^{J_k})\le (1+C)/2 .
\]
The admissibility indicator can only decrease this mean.
By \eqref{eq:holder},
\[
 (\E_\theta f_k)^r\le
     ((1+C)/2)^{r-1}\E_\theta\big(f_k e^{-(r-1)J_k}\big).
\]
Retaining $f_k$ allows us to count records on admissible paths
alone.

Choose an integer $r\ge2$ satisfying
\[
   r-1\ge C_c(1+A'),\qquad (r-1)a\ge300(12+A').
\]
This fixes $a_0,\sigma$ in \eqref{eq:levels} before we choose
$v=\min(\sigma/8,a_0^2)$. For $H_0=\lfloor D/3\rfloor$
and throughout a retained segment
\[
 \theta D\le M_j\le 8\theta D+1+h\le10\theta D,\qquad
                     \theta e\le4s
\]
by \eqref{eq:levels} and $h,p\le vs$. Take
$\mathcal B=\{k:1\le |k|\le2^{vs}\}$.

If $\theta\ge d$, separate on
$[\lfloor H_0/2\rfloor,H_0-1)$. Its binary cost and the initial
ternary exponent there are both at least $\sigma s$. The latter
plus the final inverse exponent is at most $(10+6/d)s$. Hence
Lemma~\ref{lem:separate} applies uniformly, including comparison
with zero. Each frequency needs a different label and satisfies
$C_cJ_k\ge\log(\sigma s)$. We obtain
\[
           \sum_{k\in\mathcal B} e^{-(r-1)J_k}
                         \le C_c(\sigma s)^{-A'} .
\]
If $\theta<d$, use
$L=\lceil64\theta D\rceil$, $q=\lfloor1/(300\theta)\rfloor+1$.
Then $1/300\le\theta q\le1/250$. Uniformly for large $s$,
\[
 \frac{qL}{D}\le(\theta q)\left(64+\frac1{\theta D}\right)
       \le\frac{65}{250}<\frac13 ,
\]
since $\theta D\ge64\sigma s$. Thus $qL\le H_0$ even after rounding.
With $t=\lfloor L/2\rfloor$ we have $t+2\ge\sigma s$, and in
each block
\[
        2|k|<3^{\theta D}\le3^{M_t}\le3^{10\theta D}<2^{2(L-1-t)}.
\]
Use \eqref{eq:shortmoment} with $a'=a\theta(r-1)$
to bound the sum by $2(\sigma s)^{-A'}$,
since $qa\theta(r-1)\ge12+A'$. The comparison
\eqref{eq:sumcost} holds on each fixed word. The $q$ short
records require no independence and the moment constant
$((1+C)/2)^{r-1}$ is paid only once per segment.

In both cases sum the moment inequality over $k$ before taking
the last expectation. On admissible paths use $f_k\le1$ and the
preceding record bound, and elsewhere use $f_k=0$.
Thus Lemma~\ref{lem:aggregate} applies with $L_0=O(s^{-A'})$.
The term $4s(s+1)L_0$ is $O(s^{-A})$ by the choice of $A'$.
Since $v\log 2\le a_0^2$, the remaining error is
$O(r s e^{-a_0^2s})$. This proves the proposition and
completes the proof of Theorem~\ref{thm:band}.
\end{proof}

\subsection{A single matching for an interior block}\label{sec:block}

For a word embedded in a longer word, the exponents contributed
by the exterior can be large even when only a short Fourier sum is
needed. We separate these two parameters. In this subsection $d$
denotes the length of the block, so $S=d$ in \eqref{eq:zright}.
We use its uniform law with the first letter one and $s$ ones in all.
Write $\suc_k(\mathcal T;h,p)$ to show the dependence of the
white mixed count on the chosen pairs and the two exponents.

\begin{proposition}[One matching for linear initial exponents]\label{prop:blocks}
Let $0<\epsilon<1/2$ and $B_1,A,\gamma>0$. There are $u,C>0$
such that for all sufficiently large $d$ and all integers
$\epsilon d\le s\le(1-\epsilon)d$, there is a family
$\mathcal T$ of disjoint adjacent pairs in positions $1,\ldots,d-1$
such that for every $0\le h,p\le B_1d$ integral,
\begin{equation}\label{eq:blockpositive}
 \sum_{1\le |k|\le 2^{ud}}
 \E_{d,s}\exp\big(-\gamma\suc_k(\mathcal T;h,p)\big)
                         \le C d^{-A}.
\end{equation}
\end{proposition}
\begin{proof}
Set $\alpha=\epsilon/2$. For large $d$ the free-letter density
$\theta=(s-1)/(d-1)$ lies in $[\alpha,1-\alpha]$.
Take the compact coefficient $2\alpha^2(1-e^{-2\gamma})$ and
choose $r$ for the compact bound in the preceding proof.
Use exactly the segments $I_i$ at $n=d-1$ and all their successive
pairs. Apply \eqref{eq:valid} first to the unshifted grids.
Adding $h$ to the initial ternary exponent never decreases any
$M_j$ and increases it by at most $h$. Adding $p$ to the initial
binary exponent leaves every difference $E_j-E_i$ unchanged.
Thus the two lower bounds for separation still hold. The upper
bound on the sum of the exponents in Lemma~\ref{lem:separate}
becomes
\[
                (10+6/\alpha+2B_1/\epsilon)s .
\]
The compact observation estimate is uniform over these initial
exponents. Neither the admissibility test nor the binomial deviation
bound has changed. The same moment argument and
Lemma~\ref{lem:aggregate} therefore apply with frequency limit
$2^{vs}$ and bound $C' s^{-A}$. Take $u=\epsilon v$ and
$C=C'\epsilon^{-A}$.
\end{proof}

\begin{corollary}[Conditional Fourier sums and translated intervals]\label{cor:conditional}
For $\epsilon,B_1,A$ as above there are $u,v,C>0$ and, for each
admissible $d,s$ with $d$ large, one matching $\mathcal T$
such that the following holds for every $0\le h,p\le B_1d$ and
every observation $\mathcal F$ invariant under its swaps.
On each nonempty fibre $t$ let $\E_t,\Prob_t$ denote conditional
expectation and probability, and put
\[
 F=\lfloor2^{ud}\rfloor+1,\qquad
 \sigma_t=\sum_{0<|k|<F}\big|\E_t\e(kY)\big|.
\]
Writing $\pi_t$ for the mass of $t$, we have
\begin{equation}\label{eq:conditional}
             \sum_t \pi_t\sigma_t\le C d^{-A}.
\end{equation}
There are $e_t\ge0$ with $\sum_t\pi_t e_t\le C d^{-A}$ such that
on every fibre, for every real function $x$ with $|x-Y|\le2^{-s}$,
\begin{equation}\label{eq:nearband}
          \sum_{0<|k|<F}\big|\E_t\e(kx)\big|\le e_t.
\end{equation}
With the same $e_t$, simultaneously for all such $x$, real shifts
$b$ and intervals $I\subset[0,1]$ of length $w\ge2^{-vd}$,
\begin{equation}\label{eq:blockwindow}
       \left|\Prob_t(\{x+b\}\in I)-w\right|\le w e_t .
\end{equation}
In particular $x$ can be $X$ or $Y$ of \eqref{eq:xy}.
\end{corollary}
\begin{proof}
Take the pairs in Proposition~\ref{prop:blocks} at
$\gamma=\gamma(\delta)$. Apply Lemma~\ref{lem:orient} on
each fibre and average the resulting positive majorants.
This gives \eqref{eq:conditional} with a constant $C_0$.
Decrease $u$ so that $3u\le\epsilon$. For $L=2^{ud}$,
\[
 \sum_{0<|k|<F}\big|\E_t\e(kx)\big|
 \le\sigma_t + 4\pi L^2 2^{-s}\le\sigma_t + 4\pi d^{-A}
\]
for large $d$. Indeed, there are at most $2L$ terms and each
changes by at most $2\pi L2^{-s}$.
For \eqref{eq:blockwindow} choose $6v\le u$.
Then $R=2^{2vd}$ satisfies $R^3\le F$ and $2^{-s}\le1/R$.
Apply \eqref{eq:translated} on each fibre, keeping its full
$1+\sigma_t$ factor. Since $(Rw)^{-1}\le2^{-vd}\le d^{-A}$
for large $d$, take
\[
               e_t=\sigma_t+6d^{-A}(1+\sigma_t)+4\pi d^{-A}.
\]
Their weighted mean is at most $(C_0+12+4\pi)d^{-A}$ as soon as
$C_0d^{-A}\le1$. Use \eqref{eq:compare} for the last assertion.
\end{proof}

For fixed $h,p$ and observation, Markov's inequality gives
\[
       \sum_{t:\,e_t>d^{-A/2}}\pi_t\le C d^{-A/2}.
\]
Outside these fibres the two bounds hold with error parameter
$d^{-A/2}$ for every allowed choice of coordinate and interval.
The order of the averages also allows arbitrary complex weights
$|a_{k,t}|\le1$. For example, by \eqref{eq:nearband},
\begin{equation}\label{eq:weighted}
 \sum_{0<|k|<F}\left|\sum_t\pi_t a_{k,t}\E_t\e(kx_t)\right|
       \le \sum_t\pi_t e_t\le C d^{-A}
 \qquad (|x_t-Y|\le2^{-s}\text{ on }t).
\end{equation}
The intervals and translations in \eqref{eq:blockwindow} may
also depend on $t$. The same matching
works for all $h,p$, but each estimate is for fixed exponents.
It gives no bound for a supremum over the exponents inside the
expectation, or for the relative error on each separate fibre.
The interval bound concerns the circle itself. The number $3^h2^p$
of residue cells here can exceed the number of words.

\begin{corollary}[A block with a free first letter]\label{cor:freeblock}
For $d,s$ as in Proposition~\ref{prop:blocks}, sample uniformly
among \emph{all} $\binom{d}{s}$ words. Denote the positions of
the ones by $0\le b_1<\cdots<b_s<d$. Use the first
expressions for $X,Y$ in \eqref{eq:xy}, with
$B=\sum_{i=1}^s 3^{s-i}2^{b_i}$, $N=2^d$ and $M=3^s$.
There is a matching in positions $0,\ldots,d-1$ for which
\eqref{eq:nearband} and \eqref{eq:blockwindow} hold with
$|x-X|\le 2^{-s}$ in place of $|x-Y|\le 2^{-s}$, with the same
quantifiers as in Corollary~\ref{cor:conditional} and possibly
different $u,v,C$. This includes both $X$ and $Y$.
\end{corollary}
\begin{proof}
Prepending a one gives a bijection onto the words of length
$d+1$ with $s+1$ ones and first letter one. Apply
Corollary~\ref{cor:conditional} with $\epsilon/2$.
All the pairs lie in the original block, so the bijection respects
the swaps and their invariant observations. The new numerator is
$3^s+2B$, so the new source coordinate $X^+$ satisfies
\begin{equation}\label{eq:prepend}
 3X^+\equiv X+
   \frac{[-3^{-(s+h)}3^s]_{2^{d+1+p}}}{2^{d+1+p}}\pmod 1 .
\end{equation}
The added term is independent of the word. Thus, on every
fibre, the absolute coefficient at $k$ for $X$ equals that at
$3k$ for $X^+$. If the available exponent for $X^+$ is $u_0$,
choose $0<u<u_0$ with $3u\le\epsilon$. Then
$3\cdot2^{ud}\le2^{u_0(d+1)}$ for large $d$.
The absolute sum for $X$ is bounded by the old error on the
fibre. Moving to $x$ costs at most $4\pi 2^{2ud-s}$ in this sum.
Apply \eqref{eq:translated} as in the preceding proof with
$6v\le u$. The resulting common error still has mean $O(d^{-A})$.

Finally, shifting each one position down by $b_1$ reduces the
length by $b_1$ and divides both $B$ and $N$ by $2^{b_1}$.
Thus the bound for $B/(NM)$ in Lemma~\ref{lem:circle} still
holds, and $0<Y-X<2^{-s}/K$.
\end{proof}

\section{Characters of the raw sums}\label{sec:raw}

Continue at fixed total. The carry $c$ in
Lemma~\ref{lem:coordinates} depends on the word. We will compare
the change of a character with the change of the enlarged
coordinate, keeping this quotient throughout.

\begin{lemma}[Exchange of two adjacent letters]\label{lem:swap}
For the exchange $10\mapsto01$ at positions $j,j+1$, let $i$
be the rank of its one and $L=S-j\ge2$. Let $U,V$ be the balanced
integer representatives of $2^{-L}\bmod 3^i$ and
$-3^{-i}\bmod 2^L$ respectively. Then
\[
 \Delta W=3^{s-i}U,\qquad
 \Delta Z=2^j V,\qquad 2^L U-3^i V=1.
\]
In particular both $|\Delta W/M|$ and $|\Delta Z/N|$ are less
than $1/2$. For a prescribed family of disjoint pairs these
changes are independent of the orientations of the other pairs.
\end{lemma}
\begin{proof}
Only the term of rank $i$ moves. For $u_0=[2^{-L}]_{3^i}$,
$[2u_0]_{3^i}-u_0=U$, by considering the two halves of the
residue interval. Now $N\Delta W-M\Delta Z=2^j3^{s-i}$, so
$\Delta Z=2^j(2^LU-1)/3^i$. The quotient is an integer congruent
to $-3^{-i}$ modulo $2^L$ and has absolute value less than
$2^{L-1}$ since $|U|\le(3^i-1)/2$ and $L\ge2$. The ranks and the
positions determining each exchange stay fixed when the other
pairs are turned.
\end{proof}

\subsection{Large orders}

For $0\le a<H$, $0\le b<P$ set
\[
 \Phi=aZ/H+bW/P,\qquad \zeta=aN/H+bM/P\pmod1 .
\]
As $N,M$ are units at the respective moduli, these characters
correspond bijectively to $\zeta\in K^{-1}\Z/\Z$. By
\eqref{eq:compare} we have $\Phi\equiv-\zeta(w_0-c)\pmod1$.
For any integers $r,d$ with $r\zeta\equiv d/K\bmod1$ it follows
that
\begin{equation}\label{eq:translate}
 r\Phi\equiv -dY+\frac dK\frac WM\pmod1.
\end{equation}
This identity uses the actual change of the raw sum.

Put $R_0=\lceil4/\delta\rceil$, $D_0=R_0(R_0+1)/2$ and
$\gamma=\gamma(\delta/(2R_0))$ as in Lemma~\ref{lem:orient}.

\begin{lemma}[Transferring the absolute sum]\label{lem:large}
For any deterministic matching $\mathcal T$ the contribution of
$\ord(\zeta)>R_0$ to \eqref{eq:absraw} is at most
\[
  D_0\sum_{0<|d|<K}\E\exp(-\gamma\suc_d).
\]
There are at most $D_0$ remaining nonzero characters. In particular
a uniform bound $b_0\ge0$ for their absolute values contributes at
most $D_0b_0$ to the full sum.
\end{lemma}
\begin{proof}
Of the $R_0+1$ points $0,\zeta,\ldots,R_0\zeta$ two have circular
distance at most $1/(R_0+1)$. As $K\zeta$ is integral, we may
choose $1\le r\le R_0$ and $d$ with
$r\zeta\equiv d/K\bmod1$ and $|d|/K\le1/(R_0+1)$.
For large order $d$ is nonzero. If a mixed pair has
$|\br{d\Delta Y}|>\delta$ then Lemma~\ref{lem:swap} and
\eqref{eq:translate} give
\[
 |\br{\Delta\Phi}|\ge r^{-1}|\br{r\Delta\Phi}|
                    >\delta/(2R_0).
\]
By Lemmas~\ref{lem:swap} and~\ref{lem:orient},
$|\E\e(\Phi)|\le\E e^{-\gamma\suc_d}$.
For fixed $r,d$ the equation for $\zeta$ has at most $r$ solutions.
In fact, taking the representative in $[0,1)$, the integer
$\lfloor r\zeta\rfloor$ lies in $[0,r)$ and the fractional part of
$r\zeta$ is prescribed. Thus $d$ occurs at most $D_0$ times.
For the remaining characters choose a period $1\le r\le R_0$ and
use the same count at $d=0$.
\end{proof}

Since $K\le2^{vs}$, choose the matching from
Theorem~\ref{thm:band}. The sum over the large orders is then
$O_{\epsilon,A}(s^{-A})$ by \eqref{eq:positive}.

\subsection{The remaining orders}

Suppose $1<\ord(\zeta)\le R_0$. There are at most
$\sum_{l=2}^{R_0}l$ such characters. If $b\ne0$ an exchange with
$U$ odd makes $\Delta\Phi$ nonintegral. Its nontrivial binary
denominator cannot be canceled by the ternary part. If $b=0$
we have $a\ne0$ and an exchange with $3\nmid V$ suffices. Call
these exchanges successful in their respective cases. Each gives
a change at distance at least $1/R_0$ from the nearest integer,
since the order of the character on the product group is
$\ord(\zeta)$. Use $\gamma_1=\gamma(1/(R_0+1))$ in the orientation
bound.

Read from the right. After $t$ letters put $i=s-r_t$, $L=t+2$
and define $U_t,V_t$ by Lemma~\ref{lem:swap} as if the next two
letters were mixed. Then $x_t=U_t/3^i$ is exactly \eqref{eq:zright}
at $k=1$, $p=h=0$. All these quantities are known before the next
letter. We record the deterministic facts about these representatives.

\begin{lemma}[Finding an odd representative]\label{lem:opportunity}
If the next letter is $e\in\{0,1\}$ and $i'=i-e\ge1$, then
\begin{equation}\label{eq:Ustep}
 i'=i-e,\qquad 2U_{t+1}\equiv U_t\bmod3^{i-e}.
\end{equation}
If $U_t$ is even, $2|U_{t+1}|\le |U_t|$. If $U_t$ is odd and
$3\mid V_t$, reading a zero gives $3\nmid V_{t+1}$.
From $|x_t|>10^{-5}$ with $i\ge29$, one can reach an odd
representative by reading at most 27 letters, all ones except
possibly a final zero.
\end{lemma}
\begin{proof}
By the two unit identities there is an integer $c$ with
\[
 2U_{t+1}=U_t+3^{i'}c,\qquad V_{t+1}=3^eV_t+2^L c .
\]
This proves \eqref{eq:Ustep}. For even $U_t$, the next representative
is the balanced residue of $U_t/2$, which gives the inequality.
When $U_t$ is odd and $e=0$, the integer $c$ is odd and
$|c|<3/2$, hence $c=\pm1$. This proves the assertion about $V$.

Suppose $U_t$ is even. If $|U_t|\ge 3^{i-1}$, equality is excluded
by parity. The two possible next letters give $U_t/2$ and
$U_t/2-\operatorname{sgn}(U_t)3^{i-1}$, of opposite parity.
If $|U_t|<3^{i-1}$, a one gives $U_t/2$ and multiplies $|x_t|$
by $3/2$. If no permitted string succeeded, these exact halvings
would continue along 27 ones. This is impossible since
$10^5\,2^{27}<2\cdot3^{27}$ and the last representative still
has $|x|<1/2$.
\end{proof}

When $U_t$ is odd and $i\ge2$, a successful exchange can be
prescribed using at most three letters and exactly one occurrence of $1$. In the
binary case just prescribe a mixed pair, and do the same in the
ternary case if $3\nmid V_t$. Otherwise read a zero and use a mixed
pair at the next position, by Lemma~\ref{lem:opportunity}.

\begin{lemma}[An auxiliary matching]\label{lem:mask}
Take auxiliary bits on a prefix of free positions in read order,
independent of the letters. Select the pairs with auxiliary bits
$10$. If $G$ counts the selected successful mixed pairs, then
under the fixed-total law including the auxiliary bits, denoted
here by $\E_*$,
\begin{equation}\label{eq:match}
 |\E_*\e(\Phi)|\le\E_* e^{-\gamma_1 G}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the mask before exposing any letters. Its occurrences of
$10$ cannot overlap, and independence leaves the uniform
fixed-total law unchanged. For these deterministic pairs apply
Lemmas~\ref{lem:swap} and~\ref{lem:orient} with the distance
estimate above. The left side is the same for every mask, so
averaging the right side proves \eqref{eq:match}.
\end{proof}

\begin{lemma}[A comparison with frequency one]\label{lem:tilt}
There is a $c>0$ depending only on $\epsilon$ such that, for
$S\ge(1+\epsilon)s$ and $s\ge2$, every nonzero character of
order at most $R_0$ satisfies
\begin{equation}\label{eq:onecompare}
 |\E\e(\Phi)|\le
 T\,\E\exp\big(-(c/30)\suc_1\big)
  +4e^{(1+60c)/30}s/T \qquad(T>0).
\end{equation}
Here $\suc_1$ uses $h=p=0$ and \emph{any} deterministic matching
of the free positions. The character itself can have arbitrary
moduli $H,P$ as above.
\end{lemma}
\begin{proof}
Use independent fair auxiliary bits throughout the free word.
For the moment replace its $m=S-1$ free letters by independent
Bernoulli variables of parameter $\theta=(s-1)/m$. Write
$\E_0$ for this law with its auxiliary bits. We use
\[
 r=\min\{1/4,\epsilon/(1+\epsilon)\}\le 1-\theta,\qquad
 P_0=r^{30}2^{-30},\qquad
 \rho=(1-e^{-2\gamma_1})/2 .
\]
Choose $0<d\le1/16$ with $16d\le\rho P_0$ and $0<c\le d\delta/128$.
Set $\tau=d\theta$ if $\theta\le1/4$ and $\tau=0$ otherwise.

After any $0\le t\le m$ letters put $i=\max(0,s-r_t)$.
Under the fixed total this counts the remaining ones, including
the prescribed one. On the independent word it merely defines
a state after any prefix, even if $r_t\ge s$. At rank zero set
both representatives to zero, so there is no successful pair
at that rank. Put $X_t=|x_t|$ for $i\ge29$ and $X_t=0$
for lower ranks. At each $t$ with $t+30\le m$ let $B_t$
indicate that $X_t>\delta$ and
the next two letters are mixed. Let $A_t$ indicate the presence
of at least one selected successful mixed pair entirely within
the next 30 positions. The score is
\[
 Y_t=\tau(X_{t+1}-X_t),\qquad
 F_t=Y_t+cB_t-2\gamma_1 A_t .
\]
All quantities on the right use the same 30 free letters and
auxiliary bits after the past has been fixed. We claim
\begin{equation}\label{eq:opp}
 \E_0\big[\exp(F_t)\mid\text{past}\big]\le1 .
\end{equation}
For $0\le z\le1/5$ the tangent inequality $1+z\le e^z$
and its version at $-z$ give
\[
 e^z\le(1-z)^{-1}\le1+5z/4,\qquad
 e^{-z}\le(1+z)^{-1}\le1-3z/4 .
\]
Since $|Y_t|\le1/16$, $e^{Y_t+cB_t}\ge1/2$ and
$e^{Y_t}\le2$. Thus pointwise
\[
 \exp(F_t)\le e^{Y_t}+4cB_t-\rho A_t .
\]
Write $\E_t$ for the conditional expectation in \eqref{eq:opp}.
We have $\E_t B_t\le2\theta$, and at rank below 29 both $B_t$
and $Y_t$ vanish.

Suppose first $\theta>1/4$. Only $X_t>\delta$ needs attention.
By Lemma~\ref{lem:opportunity}, prescribe at most 27 letters
to reach an odd representative, with rank at least two.
Then prescribe at most three letters to make a successful pair
as above, using $10$ in read order for the mixed pair. Pad by
zeros to length 30. Given the past, call this particular word $w$.
The event that the next 30 letters and the next 30 auxiliary bits
both equal $w$ forces $A_t=1$. Its conditional probability is
$\theta^{|w|_1}(1-\theta)^{30-|w|_1}2^{-30}\ge P_0$.
This event bounds the probability of success for the original
independent mask. We never select a mask after seeing the letters.
Since $\tau=0$, the cost $\rho P_0$ more than pays $8c\theta$.

Now suppose $\theta\le1/4$ and $i\ge29$. If $U_t$ is odd, the
same construction needs only one occurrence of $1$ in the entire
word of length 30. Its joint probability is at least $\theta P_0$.
Here $\E_t e^{Y_t}\le1+2d\theta$, so
$2d\theta+8c\theta\le\rho\theta P_0$ suffices.
If $U_t$ is even, put $z=\tau X_t/2$. By \eqref{eq:Ustep}, a one
gives $Y_t\le z$ and a zero gives $Y_t\le-z$. Setting $X$ to zero below
rank 29 can only decrease the next potential. Hence
\begin{equation}\label{eq:potential}
 \E_t e^{Y_t}\le 1+(2\theta-3/4)z
     \le1-z/4=1-d\theta X_t/8 .
\end{equation}
If $X_t>\delta$, this pays $8c\theta$, and otherwise $B_t=0$.
This proves \eqref{eq:opp} without requiring independence of
$Y_t,B_t,A_t$.

Summing separately in each residue class modulo 30 gives
30 sums $F^{(j)}$ over disjoint windows within each class.
On entry to the last window in a class, its state and all earlier
scores in that class are known. Thus \eqref{eq:opp} removes this
window even though its state depends on the past. Iterating gives
$\E_0\exp(F^{(j)})\le1$, also for empty classes. Across classes
the windows may overlap. Convexity alone gives
$\E_0\exp(\sum_t F_t/30)\le1$.

Return to the fixed total. If $L$ counts the free ones, its
binomial atom at $s-1$ is maximal by the consecutive probability
ratios. Also $\E_0 L=s-1$ gives $\Prob_0(L<2s)\ge1/2$.
Thus conditioning on $L=s-1$ costs at most $4s$ on any
nonnegative test. The conditional law is precisely the one in
Lemma~\ref{lem:mask} with uniform free placement and independent
fair bits.
On that law
\[
 \sum_t Y_t\ge-1,\qquad
 \sum_t B_t\ge\suc_1-60,\qquad \sum_t A_t\le30G .
\]
The first bound telescopes. For the second, fewer than 30 starts
at the end lack room for the window. Disjoint mixed pairs
have distinct ranks, so fewer than 30 more pairs have rank below
29. At every other mixed start the rank $s-r_t$ agrees with
the rank of the exchanged one. For the last bound each marked
pair is in at most 30 windows. We conclude
\begin{equation}\label{eq:whiteopp}
 \E_*\exp\big(-D+(c/30)\suc_1-2\gamma_1G\big)\le4s,\qquad
 D=(1+60c)/30 .
\end{equation}
For $f=(c/30)\suc_1$ and $g=\gamma_1G$, the product of
$Te^{-f}$ and $(e^D/T)e^{-D+f-2g}$ is $e^{-2g}$.
Their sum bounds $e^{-g}$. Apply \eqref{eq:match} and
\eqref{eq:whiteopp} to obtain \eqref{eq:onecompare}.
\end{proof}

\begin{lemma}[Bounded orders]\label{lem:small}
Uniformly over the remaining characters,
$|\E\e(\Phi)|\ll_{\epsilon,A}s^{-A}$ for every $A>0$.
\end{lemma}
\begin{proof}
Use Theorem~\ref{thm:band} with $h=p=0$, exponent $2A+1$
and rate $c/30$ from Lemma~\ref{lem:tilt}. Keep the
term at frequency $1$ in \eqref{eq:positive}. For this
matching set $T=s^{A+1}$ in \eqref{eq:onecompare}. The first term
is $O(s^{A+1}s^{-(2A+1)})$ and the second is $O(s/s^{A+1})$.
Both are $O(s^{-A})$.
\end{proof}

\begin{lemma}[Product inversion]\label{lem:inversion}
For any finite law on the unreduced pairs, write $\Sigma$ for the
sum on the left in \eqref{eq:absraw}. Then for all $c,d$,
\[
 \left|K\Prob(Z\equiv c\bmod H,\ W\equiv d\bmod P)-1\right|\le\Sigma.
\]
\end{lemma}
\begin{proof}
For integral $x$ and $m\ge1$ the sum of $\e(j(x-c)/m)$ for
$0\le j<m$ is $m$ if $x\equiv c\bmod m$ and zero otherwise.
This follows by a geometric progression after reduction modulo $m$.
Multiply the two identities for the specified classes and take
expectations. The zero pair contributes one. The remaining terms
are the coefficients in \eqref{eq:absraw} multiplied by phases
of modulus one, so the triangle inequality gives the bound.
\end{proof}

\begin{proof}[Proof of the raw part of Theorem~\ref{thm:joint} at fixed total]
Combining Lemmas~\ref{lem:large} and~\ref{lem:small} gives \eqref{eq:absraw}.
Apply Lemma~\ref{lem:inversion}.
\end{proof}

\section{Geometric sampling and the future orbit}\label{sec:finish}

\begin{lemma}[Mixing over total times]\label{lem:mixlaw}
For $s\ge1$, write $n=S-s$. The excess $n$ under the geometric
law has probabilities and generating function
\[
 \pi_n=\binom{s+n-1}{s-1}\mu^{-s}(1-\mu^{-1})^n,\qquad
 \sum_{n\ge0}\pi_n z^n
    =\bigg(\frac{\mu^{-1}}{1-(1-\mu^{-1})z}\bigg)^s
             \quad(0\le z\le1).
\]
Conditionally on $n$ the word is uniform. Given $\epsilon>0$,
choose $0<u\le\epsilon$ so small that $2^{2u}<1+\epsilon/2$.
Uniformly for $\mu\ge1+\epsilon$ and any $1\le K'\le2^{us}$,
\begin{equation}\label{eq:mixloss}
 K'\sum_{n<us}\pi_n
 \le \left(\frac{2^{2u}}{1+\epsilon/2}\right)^s .
\end{equation}
Suppose that for $n\ge us$ a fixed-total probability $p_n$
satisfies $|B p_n-1|\le b$ for some $1\le B\le K'$ and $b\ge0$.
The same bound holds for $\sum_n\pi_n p_n$ with the right side of
\eqref{eq:mixloss} added to $b$. This also works for just the
upper bound and for an absolute sum of at most $K'$ Fourier
coefficients bounded in sum by $b$ at each retained total.
\end{lemma}
\begin{proof}
For any list of nonnegative integers $z_i=e_i-1$ with sum $n$,
the ordered one positions start at zero, are separated by the
positive gaps $z_i+1$ and have terminal position $s+n$ appended.
Reading successive differences and subtracting one inverts the
map. Thus there are $\binom{s+n-1}{s-1}$ words, each of
probability $\prod_i\mu^{-1}(1-\mu^{-1})^{z_i}$. This gives the
first formula. Multiplying the $s$ convergent geometric series
gives the second and normalization at $z=1$.

At $z=1/2$ the generating function is $(2/(1+\mu))^s$.
On $n<us$ we have $1\le2^{us}2^{-n}$, proving \eqref{eq:mixloss}.
Now use $|B p_n-1|\le B$ on the discarded set. For the Fourier
sum, average each coefficient before taking the absolute value
and bound by the average of its modulus. Each discarded total
costs at most $K'$ before multiplication by its probability.
\end{proof}

\begin{proof}[Proof for geometric gaps]
Use the fixed-total results with $u$ from Lemma~\ref{lem:mixlaw}
in place of $\epsilon$ and reduce the width to at most $u$.
All totals $S\ge(1+u)s$ are retained. Apply the lemma with
$K'=B=Q$ for the two window tests, $K'=B=K$ for the joint and real
projections, and $K'=P$, $B=P/2$ for an odd endpoint when $p\ge1$.
For \eqref{eq:absraw} take $K'=K$ and use the $K-1$ nontrivial
characters. The added error is exponentially small in $s$ in
every case. This proves Theorems~\ref{thm:odd}, \ref{thm:joint},
\ref{thm:window} and~\ref{thm:real}.
\end{proof}

\begin{corollary}[The two push-forward bounds]\label{cor:rees}
Fix $\epsilon>0$ and $c>0$. For some $w>0$, under either law,
simultaneously for $s\ge1$, $0\le p\le ws$, all sets $D$ of classes
modulo $P=2^p$ and all classes $b$, we have
\begin{align*}
  \Prob(\Syr^s(N_*)\bmod P\in D)
    &\le 4\#D/P\le 4s\#D/P,\\
  \left|\Prob\bigg(-3^s\sum_{i=1}^s\sum_{j=0}^{p-1}
       a_{L_i+j,i}2^j\equiv b\bmod P\bigg)-P^{-1}\right|
    &\le c/P .
\end{align*}
For geometric gaps these imply Conjectures~1 and~4.1 in
\cite{rees}. For the first bound alone, the width can be
chosen independently of $c$.
\end{corollary}
\begin{proof}
Use $A=1$. For $p\ge1$, the true endpoint is odd. As soon as the
relative error in Theorem~\ref{thm:odd} is at most one, each class
has probability at most $4/P$. Add over $D$. For the second bound
use \eqref{eq:digits} and take $h=0$ in the raw estimate in
Theorem~\ref{thm:joint}. Its relative error is at most $c$ for
sufficiently large $s$.

For either estimate, given a starting threshold $s_0$, reduce its
width to at most $1/(s_0+1)$. Now $1\le p\le ws$ implies
$s\ge s_0+1$. At $p=0$ there is just one class, so both bounds
hold for every $s$. We may take the smaller of the two widths
for the simultaneous conclusion. In the notation of
\cite[Conjecture~4.1]{rees}, fix $c_*>0$ and use $c=c_*$.
Since $c_*/P\le c_1/P$ for every $c_1\ge c_*$, this single
$w(\epsilon,c_*)$ is a positive lower bound for the admissible
width $c_0$ throughout $\mu\ge1+\epsilon$, $c_1\ge c_*$.
\end{proof}

There is also a direct way to recover the factor $4s$ from the
digit bound alone, as in \cite[Corollary~4.2]{rees}. Write
$c_{\rm carry}$ for the carry in \eqref{eq:actual}. Since
$0\le c_{\rm carry}<s$ and $d\in\{0,1\}$,
$y-W=(d-c_{\rm carry})M$ lies in $M\{1-s,\ldots,1\}$.
With digit tolerance $c_1$ this gives
\[
 \Prob(y\bmod P\in D)
 \le\sum_{j=1-s}^{1}\Prob(W\bmod P\in D-jM)
 \le (1+c_1)(s+1)\#D/P .
\]
This union bound allows arbitrary dependence between the carry
and $W$. Taking $c_1=1$ gives $2(s+1)\le4s$. The endpoint law
removes the factor $s$ and supplies a lower bound on odd classes.

\subsection{Parity words after the last specified odd step}\label{sec:future}

\begin{corollary}[A joint law for the actual pair]\label{cor:actualpair}
For every $A>0$ there is $v>0$ such that, for $p\ge1$ and
$p+h\log_2 3\le vs$, under either law, uniformly in $a$ and odd $b$,
\[
 \Prob(N_*\equiv a\bmod 3^h,\ \Syr^s(N_*)\equiv b\bmod 2^p)
  =\frac{2}{3^h2^p}(1+O_{\epsilon,A}(s^{-A})).
\]
Conditionally on $N_*\equiv a\bmod 3^h$, any event specified by a
set of odd endpoint classes thus has probability, for sufficiently
large $s$, equal to its uniform odd-class probability times $1+O_{\epsilon,A}(s^{-A})$.
\end{corollary}
\begin{proof}
Take $q=0$, $J=[0,1]$ and sum \eqref{eq:actualwindow}
over both branches. This works under both laws, although $N$ can
depend on the random total. For the denominator use this estimate at $p=1$, $b=1$, since the endpoint is always odd.
The denominator is therefore $3^{-h}(1+e_0)$. Write $1+e_b$
for the relative factor at an odd class $b$ at the requested
precision. Once $|e_0|,|e_b|\le t=Cs^{-A}\le1/2$, the denominator
is positive and
\[
 \left|\frac{1+e_b}{1+e_0}-1\right|\le4t .
\]
Multiply by $2^{1-p}$ and sum the absolute errors over the
specified classes.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:word}]
For the event $E$ of that corollary, \eqref{eq:actualwindow}
with $p=1,b=1$ gives
$\Prob(E)=(H2^{q+1})^{-1}(1+O_{\epsilon,A}(s^{-A}))>0$
for sufficiently large $s$. Prepend one to $\omega$. The resulting
word of length $m+1$ picks out one odd class $b$ modulo $2^{m+1}$
by Lemma~\ref{lem:coordinates}. Use \eqref{eq:actualwindow} again
with this $b$ and $p=m+1$, and divide by the first estimate.
The ratio bound in Corollary~\ref{cor:actualpair} proves the claim.
That corollary also gives the version conditioning on just the
initial class.
\end{proof}

\begin{corollary}[Future waiting times and decrease]\label{cor:future}
Under either conditioning of Corollary~\ref{cor:word}, with the
corresponding restriction on $m$ and sufficiently large $s$, let
$\Prob_*$ denote the conditional law. Write $R_j$ for the sum of
the next $j$ division exponents starting at $y$.
\begin{enumerate}
\item Each specified list of $j\ge1$ positive gaps of total $L\le m$
has probability $2^{-L}(1+O_{\epsilon,A}(s^{-A}))$.
If $4j\le m$, the total variation distance of the law of these
$j$ gaps from independent positive geometric gaps of mean two
is at most $C_{\epsilon,A}s^{-A}+(9/10)^m$.
\item For every integer $J\ge1$,
\begin{equation}\label{eq:decrease}
 \Prob_*\big(\exists j\ge J,\ 4j\le m:
                \Syr^j(y)\ge (5/6)^j y\big)
                       \le 1400\,(997/1000)^J .
\end{equation}
\end{enumerate}
\end{corollary}
\begin{proof}
Use \eqref{eq:predict} for all lengths up to $m$, with a common
relative error at most $\eta=C_{\epsilon,A}s^{-A}\le1$.
A list of sum $L$ specifies the $L$ parities from dates one to
$L$, with a final one. Write $\mathbb P_\mu$ for the product law
of $j$ positive geometric gaps of mean $\mu$ on the space of
lists. The mass of this list under $\mathbb P_2$ is $2^{-L}$,
proving the first assertion.

For $4j\le m$ and $L>m$ the pointwise ratio of list masses is
\[
 \frac{\mathbb P_2}{\mathbb P_3}
       =2^j(3/4)^L\le (9/10)^m,
\]
since $2\le(6/5)^4$. Hence $\mathbb P_2(R_j>m)\le(9/10)^m$.
For an arbitrary event of lists, sum the lower estimates for its
members of length in time at most $m$. The deficit from its
$\mathbb P_2$ probability is at most $\eta+(9/10)^m$.
Apply the same argument to its complement. This proves the
total variation bound in the convention of the supremum over events.

Set $\xi=997/1000$. If $8L\le15j$, then
\[
 \frac{\mathbb P_2}{\mathbb P_{15/8}}
      =(15/16)^j(15/14)^{L-j}\le\xi^j
\]
by $(15/16)^8(15/14)^7\le\xi^8$. All these lists fit in $m$,
so $\Prob_*(8R_j\le15j)\le 2\xi^j$. Also
$\Prob_*(y<2^j)\le2(1/8)^j$ by covering these values by at
most $2^j$ odd classes modulo $2^{4j+1}$ and using the bound
for the corresponding words of length $4j$.

For $y\ge2^j$ and $8R_j\ge15j$, apply the affine identity
and the bound for $B$ in Lemma~\ref{lem:circle} to the future list.
They give
\[
 (6/5)^j\frac{\Syr^j(y)}{y}
 \le(6/5)^j\left(\frac{3^j}{2^{R_j}}+(3/4)^j\right)
 \le 2(99/100)^j,
\]
using $(18/5)^8\le2^{15}(99/100)^8$. If the last expression
is at least one we may bound the probability at that time by
$1\le2\xi^j$. Otherwise the event at that time requires one of
the two exceptions just bounded. Either way its probability is
at most $4\xi^j$. Sum over $j\ge J$ and use $4/(1-\xi)<1400$.
\end{proof}

The comparison is with the actual endpoint $y$ after the specified
gaps. In particular, $h=0$ in the version conditioning only on
the initial class gives an unconditional statement about the
sampled words. The time limit in \eqref{eq:decrease} depends on
the precision left after specifying the initial information.

\begin{corollary}[A simultaneous decrease from the odd endpoint]\label{cor:reesdecrease}
For every $\epsilon>0$ there is a $w>0$ such that under either
law, for $s\ge1$ and all integers $0\le p\le ws$,
\[
 \Prob\left(\exists j\in[p/4,p]\cap\Z:
   \Syr^{s+j}(N_*)\ge 2^{-j/5}\Syr^s(N_*)\right)
                 \le s\,2^{-p/1024}.
\]
\end{corollary}
\begin{proof}
The bound is trivial for $p=0$. For $p>0$ take $m=4p$ and
$J=\lceil p/4\rceil$ in Corollary~\ref{cor:future}, with $A=1$
and only the trivial starting class prescribed.
Choose $5w\le v$ so that $m+1\le vs$. Shrink $w$ further so
that a positive $p$ requires $s\ge1400$ and the estimate applies.
Since $2<(6/5)^5$, a failure here is a failure of the decrease
in \eqref{eq:decrease}. The bound follows from
$(997/1000)^{256}<1/2$ and $4J\ge p$.
\end{proof}

In particular this gives the decrease in Rees
\cite[Corollary~4.2, (4.2.2)]{rees} throughout the requested
range $p/4\le j\le p/3$. The extension up to $p$ uses a smaller
width to allow more observed bits. One can take the minimum with
the width of Corollary~\ref{cor:rees} for the digit test.

\subsection{Integer counts on translated intervals}\label{sec:integers}

There is a direct counting interpretation of the fixed-total
estimate. We state it for the shortcut map, so the last output
may be even. Write $\log_2^+ x=\max(0,\log_2 x)$ for $x>0$.

\begin{theorem}[A fixed number of odd inputs on a translated interval]\label{thm:translated}
For $\epsilon,A>0$ there exists $v>0$ such that the following
holds uniformly for large $s$, $S\ge(1+\epsilon)s$, $X\ge0$,
$L>0$ and $h,p\ge0$ with
\begin{equation}\label{eq:translatebudget}
            \rho h+p+\log_2^+(2^S/L)\le vs .
\end{equation}
Count the odd integers $x\in[X,X+L)$ for which exactly $s$ of
$x,Tx,\ldots,T^{S-1}x$ are odd and
\[
                x\equiv a\bmod 3^h,\qquad T^S x\equiv b\bmod 2^p.
\]
For every $a,b$ the count is
\begin{equation}\label{eq:integercount}
           \binom{S-1}{s-1}\frac{L}{2^S3^h2^p}
                     (1+O_{\epsilon,A}(s^{-A})).
\end{equation}
If both initial parities are allowed, replace
$\binom{S-1}{s-1}$ in \eqref{eq:integercount} by $\binom{S}{s}$.
\end{theorem}
\begin{proof}
Put $\lambda=L/N$ and divide the interval by $N$. Split it at
integer points. A piece in $[j,j+1)$ of length $w_j$ takes
exactly the words for which $n/N$ lies in that piece translated
back by $j$ and
\[
           n\equiv a-jN\bmod H,\qquad u\equiv b-jM\bmod P.
\]
Indeed the integer and its image are $n+jN,u+jM$ by
Lemma~\ref{lem:coordinates}. Conversely the odd input dates of
each counted integer recover its word, and $\lfloor x/N\rfloor$
recovers $j$. All intervals are half-open. An empty final piece
is harmless.

The $w_j$ sum to $\lambda$, with at most $\lambda+2$ pieces.
Divide the count by $\binom{S-1}{s-1}$ and multiply by $K$.
By \eqref{eq:slice} the resulting quantity differs from $\lambda$
by at most
\[
       \lambda\sigma+(\lambda+2)(4\cdot 2^{-s}+7K/R).
\]
Take $F,R$ as in Corollary~\ref{cor:canonical}.
Condition \eqref{eq:translatebudget} means precisely
$K\max(1,1/\lambda)\le 2^{vs}$. Thus the last parenthesis is
$O(\min(1,\lambda)s^{-A})$, and division by $\lambda$ proves
\eqref{eq:integercount}. No lower bound on either end piece was
used.

It remains to remove the initial parity restriction. Split
$a\bmod 3^h$ into its three classes modulo $3^{h+1}$. For each
such class $a'$ choose $j\in\{1,2,3\}$ with
$a'+j2^S\equiv2\bmod 3$. For each $x$ in this class,
the integer $2(x+j2^S)-1$ is divisible by three and odd. Thus $x+j2^S$
has a unique odd predecessor
\[
 z=\frac{2(x+j2^S)-1}{3}.
\]
As $x$ runs through the class, $z$ runs through one odd class
modulo $2\cdot3^h$ in the interval with left endpoint
$(2(X+j2^S)-1)/3\ge0$ and length $2L/3$. Conversely every such
$z$ gives an $x$ in the required interval and class.
The inputs $x+j2^S$ and $x$ have the same first $S$ parity bits.
With $s$ ones, their outputs differ by $j3^s$ by the affine
formula. Thus the test on $z$ counts $s+1$ odd inputs in $S+1$
steps and requires $T^{S+1}z\equiv b+j3^s\bmod P$.

Apply the odd-start estimate with $\epsilon/2$.
Indeed $S+1\ge(1+\epsilon/2)(s+1)$ for $s\ge1$, and
$2^{S+1}/(2L/3)=3\cdot2^S/L$. Decrease $v$ to absorb this
constant factor for large $s$. Each of the three classes gives
the main term
$\binom{S}{s}L/(3\cdot2^S K)$, proving the other formula.
\end{proof}

\begin{corollary}[Fixed words before and after the interval test]\label{cor:flanks}
Prescribe any word of $D$ input parities, with $a_0$ ones, then
a block of $S$ input parities starting with one and containing
$s$ ones, then any prescribed word of $t$ input parities. Either
prescribed word may be empty. Require $x\in[X,X+L)$,
$x\equiv a\bmod 3^h$ and $T^{D+S+t}x\equiv b\bmod 2^p$.
With the same uniformity as in Theorem~\ref{thm:translated} the count
is \eqref{eq:integercount} multiplied by $2^{-D-t}$, provided
\begin{equation}\label{eq:flankbudget}
 \rho(a_0+h)+t+p+\log_2^+\!\left(\frac{2^{D+S}}{3^{a_0}L}\right)\le vs .
\end{equation}
The middle block may also have unrestricted first letter. In that
case make the same replacement of the binomial coefficient as in
Theorem~\ref{thm:translated}.
\end{corollary}
\begin{proof}
For any fixed word of length $D$ with $a_0$ ones, let $r_0$ be
its representative in $[0,2^D)$ and put $u_0=T^D r_0$.
Then $u_0<3^{a_0}$. Indeed at each step the strict integer upper
bound $2^{D-i}3^{a_i'}$ at time $i$, where $a_i'$ counts ones
so far, is preserved by the next step with the updated exponents.
In particular this works with leading zeros. All realizations
and their images have the form
\[
               x=r_0+2^D z,\qquad x'=u_0+3^{a_0}z,\qquad z\ge0 .
\]
The congruence on $x$ fixes $z$ modulo $3^h$. Thus the possible
$x'$ form exactly one class modulo $3^{a_0+h}$ among nonnegative
integers. On this progression the affine formula maps $[X,X+L)$
to an interval of length $3^{a_0}L/2^D$ with nonnegative left
endpoint, since the additive numerator is nonnegative.
At the other end, if the suffix has $a_1$ ones, write its input
and output as $r_1+2^t z',u_1+3^{a_1}z'$. The output condition
selects one class of $z'$ modulo $2^p$, hence a single class for
the suffix input modulo $2^{t+p}$. Apply
the appropriate version of Theorem~\ref{thm:translated} to $x'$
with these new moduli and interval length. The factor $3^{a_0}$
cancels in the main term, giving the claimed count.
\end{proof}

\subsection{Limits on the width}\label{sec:widths}

Rees \cite[Question~4.3]{rees} asks how large the width can be.
Two elementary restrictions apply even to an upper bound.

\begin{proposition}[Atom and support restrictions]\label{prop:limits}
Fix $\mu>1$ and suppose that under geometric sampling every
class of $W$ modulo $2^p$ has mass at most $C2^{-p}$ for all large
$s$ and $0\le p\le ws$, with $C>0$ and $w\ge0$ fixed. Then
\[
                     w\le\min(\log_2\mu,\log_2 3).
\]
The same assertion holds for $y$. At fixed total, positivity
in all $K2^q$ cells of \eqref{eq:window} for a half-open dyadic
partition of either coordinate requires
$K2^q\le\binom{S-1}{s-1}$.
\end{proposition}
\begin{proof}
The list consisting of $s$ gaps equal to one has mass $\mu^{-s}$.
Also each of the $s$ terms of $W$ is less than $3^s$. Hence
\[
                    2^p\le C\mu^s,\qquad 2^p\le Cs3^s .
\]
For $y$ use the same atom and $y<2\cdot3^s$ from
\eqref{eq:actual}. Take $p=\lfloor ws\rfloor$ and let $s$ tend to
infinity. In the fixed-total case each word belongs to exactly one
cell, so the number of occupied cells is bounded by the number of
words.
\end{proof}

We leave the optimal widths open.

\section*{Formal verification and reproducibility}

The Lean~4 project covers the 58 numbered results in
Sections~\ref{sec:results}--\ref{sec:finish}. A result may combine
several Lean theorems or use a clause or a local step of a more
general proof. For each of Theorems~\ref{thm:joint} and~\ref{thm:window},
one Lean statement gives all its clauses with a common width and
threshold. A further statement treats both conditioning events in
Corollaries~\ref{cor:word} and~\ref{cor:future} with the same constants.
For the real window, the proof applies Theorem~\ref{thm:window} at $p=1$
to show that the conditioning event has positive probability. It then
identifies a prescribed word of length $m$ starting at $Ty$ with one
odd class of $y$ modulo $2^{m+1}$. Dividing the estimate at $p=m+1$
by the one at $p=1$ gives the relative error in \eqref{eq:predict}.

The formalization defines the geometric law by mixing uniform
compositions over the excess $n=S-s$. For Lemma~\ref{lem:mixlaw}
it recovers the same probability for every event by regrouping the
product measure on vectors of geometric gaps according to their
total. For Corollary~\ref{cor:rees}, Lean also states both bounds
directly as sums with these product weights. It proves minimality
using the actual valuations along the odd orbit, and identifies
each digit offset with the sum of the corresponding suffix of
gaps. The width is common to all positive lengths and all digit
tolerances above the chosen positive lower bound. The endpoint
test uses $y$, while the digit test uses the unreduced sum $W$.
The finite implication via the $s+1$ translates is proved separately.

The order of averaging is explicit in the formal statements.
For Lemma~\ref{lem:digitloss} and Corollary~\ref{lem:long}, the
prefix bound holds for every fixed suffix. For
Corollary~\ref{cor:conditional}, the coordinate need only satisfy
the distance bound on the fibre being tested. Extending it by $Y$
elsewhere preserves the event on that fibre.

The Lean proofs take two external Diophantine theorems as explicit inputs.
The project formalizes their statements but does not prove them.
For the logarithmic bound of Bondareva, Luchin and Salikhov,
Lean proves that shifting the integer height threshold makes
the strict and inclusive conventions equivalent. It derives
\eqref{eq:weaklogs} from \eqref{eq:bls} at every positive height.
The second input is the special case of Schlickewei's Subspace
Theorem that puts the solutions of \eqref{eq:s23} on finitely
many rational lines. Lean verifies the equivalence with the following
formulation using the $2$-adic and $3$-adic norms on $\mathbb Q$.
For fixed $r$, the pairs of distinct nonzero integers satisfying the
three-place product inequality have only finitely many slopes $X_1/X_2$.
The equivalence includes clearing the denominators of these slopes.
The frequency separation in Lemmas~\ref{lem:finitesep} and~\ref{lem:separate}, the moment
estimates, the sparse grid estimate and the summation over
frequencies in Theorem~\ref{thm:band} are proved in the project.

The project fixes Lean~4.36.0 and Mathlib~v4.36.0. The file
\texttt{verification.md} links each numbered statement to the
corresponding Lean declarations and records its hypotheses.
The build and audit commands are in \texttt{README.md}.
The axiom audit permits only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Since this
audit does not detect hypotheses passed as arguments, a separate
check inspects the premises of 28 principal theorems. The audit also
compares the definitions of the two inputs with their expanded
formulas by definitional equality. Assessing the correspondence
with the written statements and the cited
external results requires human judgment. Separate Python scripts
reproduce the finite checks.

\section*{Use of artificial intelligence}

Yakun Wang initiated and directed the project, contributed preliminary mathematical ideas, and provided feedback throughout. The core mathematical approach and some of the main results emerged through iterative discussions between the author and OpenAI's GPT-6.2 and GPT-6.3 models. The models then substantially extended these initial ideas, developed and drafted the mathematical proofs, formalized the main results in Lean, and prepared and revised the manuscript. All main results have been formally verified in Lean, with two external Diophantine theorems as explicit inputs. The author has not independently checked every step of the informal proofs.

\end{document}